\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=2.6cm]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\numberwithin{equation}{section}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{proposition}[equation]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[equation]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\HW}{\mathrm{HW}}
\newcommand{\Hc}{\mathcal{H}}
\newcommand{\Df}{\mathfrak{D}}
\newcommand{\Lc}{\mathcal{L}}
\newcommand{\Msys}{\mathcal{M}}
\newcommand{\Tc}{\mathcal{T}}
\newcommand{\Tf}{\mathfrak{T}}
\newcommand{\Mf}{\mathfrak{M}}
\newcommand{\kk}{\mathbf{k}}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\Alg}{Alg}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Img}{Im}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\KS}{KS}
\DeclareMathOperator{\pr}{pr}
\title[Weil classes on non-split abelian sixfolds]{Algebraicity of Weil classes on non-split abelian sixfolds of Weil type over $\Q(\sqrt{-3})$ with Hermitian determinant $-2$}
\author[Weil classes on non-split abelian sixfolds]{Antti Hippel\"ainen}
\date{October 2026}

\begin{document}

\begin{abstract}
Let $K=\Q(\sqrt{-3})$. We give a proof that every Weil class is algebraic on every complex abelian sixfold of Weil type for $K$ whose Hermitian form has signature $(3,3)$ and determinant $-2$ modulo norms. These forms are not split, so neither Schoen's theorem on sixfolds nor the theorem on sixfolds claimed in a preprint of Markman, both of which concern split forms, applies. We model the sixfolds by the part of the Jacobian of a cover $C\to\PP^1$, branched at thirteen points, on which its group, the complex reflection group $G_{32}$, acts through its reflection representation. A degeneration argument with a ball-arithmetic certificate shows that this family dominates the nine-dimensional Shimura variety. On every member, an integral relation among characters induced from linear characters of subgroups, realized by correspondences with coefficients in the group algebra, reduces the Weil classes to the determinants of eigenspaces of eleven cyclic subcovers. A theorem of Schoen makes these determinants algebraic for the three \'etale subcovers; for the eight ramified ones we prove it for all cyclic covers of curves of degree at least $3$ with at least $3$ branch points and fully paired branching data, through a cone over a Fermat variety and Shioda's results. Specialization and isogenies then reach every sixfold. The determinant of the Hermitian form and the relation among characters are exact computations.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a smooth complex projective variety $S$, a class in $H^{2p}(S,\Q)$ is a \emph{Hodge class} if its image in $H^{2p}(S,\C)$ has type $(p,p)$, and it is \emph{algebraic} if it is a rational linear combination of fundamental classes of subvarieties of codimension $p$. Algebraic classes are Hodge classes, and the Hodge conjecture asserts the converse. It holds for $p=1$ by the Lefschetz $(1,1)$ theorem (see e.g.\ \cite{BO20}) and is open in general, already for abelian varieties.

Let $A$ be a complex abelian variety of dimension $2n$ and $K$ an imaginary quadratic field acting on $A$ up to isogeny so that both embeddings of $K$ occur with multiplicity $n$ on $H^{1,0}(A)$. Weil observed that the two-dimensional space $\HW(A)=\bigwedge^{2n}_KH^1(A,\Q)\subset H^{2n}(A,\Q)$ consists of Hodge classes, and that for a general such $A$ these classes do not lie in the subring generated by divisor classes \cite{We79}. These \emph{Weil classes} are a standard test case of the Hodge conjecture for abelian varieties. A polarization compatible with $K$ makes $H^1(A,\Q)$ a Hermitian space over $K$ of signature $(n,n)$, and by Landherr's theorem \cite{La36} its isometry class is determined by the class of its determinant in $\Q^\times/\Nm K^\times$. The form is split (Section~\ref{sec:hermitian}) exactly when this class is that of $(-1)^n$.

For $n=2$ the Weil classes are known to be algebraic for $K=\Q(\sqrt{-3})$ and every determinant by Schoen \cite{Sc98}, and a preprint of Markman claims a proof for every $K$ \cite[Corollary~1.6.1]{Ma25}, obtained from its claim for sixfolds and Schoen's degeneration argument. For $n=3$, Schoen proved algebraicity on a family of sixfolds for $K=\Q(\sqrt{-3})$ \cite{Sc98}, which Markman identifies as the split sixfolds \cite{Ma26}; his earlier preprint describes them as having trivial discriminant \cite{Ma25}, and in either description their determinant is not $-2$. That preprint claims a proof for the split sixfolds for every $K$ \cite[Theorem~1.5.1]{Ma25}. In March 2026, Mostaed's preprint described the question for the non-split sixfolds as ``completely open'' \cite{Mos26}. The theorem below was claimed first in a preprint of Severn \cite{Sev26a}, posted on 14 October 2026, unrefereed and declared to be primarily AI-generated, which uses the same family of covers by a different route (see What is new); in a later preprint the same author claims, through split abelian eightfolds of Weil type and products with elliptic curves with complex multiplication, the algebraicity of the Weil classes on every abelian sixfold of Weil type for $\Q(\sqrt{-3})$, of every determinant \cite{Sev26b}. A preprint of Bouali claims a proof of the Hodge conjecture for all smooth projective varieties \cite{Bo24}, and a preprint of OpenAI claims a proof of the Hodge conjecture for the self-powers of the Jacobian at the tensor-Hodge-generic points of families of abelian covers of curves \cite[Theorem~1.1]{OA26a}, using two companion preprints \cite{OA26b,OA26c}; we have not assessed these claims. In this note we give a proof of the following statement.

\begin{theorem}[computer-assisted]\label{thm:main}
Let $K=\Q(\sqrt{-3})$, let $A$ be a complex abelian variety of dimension $6$, and let $\iota\colon K\to\End(A)\otimes\Q$ be a homomorphism. Suppose that $A$ has a polarization $\lambda$ such that
\begin{enumerate}[label=(\alph*)]
\item the Rosati involution of $\lambda$ restricts to complex conjugation on $\iota(K)$,
\item both eigenspaces of $\iota(\sqrt{-3})$ on $H^{1,0}(A)$ have dimension $3$, and
\item the Hermitian form $h_\lambda$ of $\lambda$ (Section~\ref{sec:weiltype}) satisfies $\det h_\lambda\equiv-2\bmod\Nm K^\times$.
\end{enumerate}
Then every class in $\HW(A,\iota)=\bigwedge^6_KH^1(A,\Q)$ is algebraic.
\end{theorem}

\begin{remark}[scope]\label{rem:scope}
Since $2$ is not a norm from $K$, condition (c) excludes the split forms. No condition is imposed on the type of $\lambda$, on the order $\iota(K)\cap\End(A)$ or on $\End(A)\otimes\Q$; in particular abelian varieties with complex multiplication are included. Condition (c) is a property of $(A,\iota,\lambda)$ and not of $(A,\iota)$. If $B_1$ is an abelian threefold with an action $\iota_1$ of $K$ of signature $(2,1)$ and a compatible polarization $\lambda_1$ with Hermitian form $h_1$, then the Hermitian form of $(B_1,\bar\iota_1,c\lambda_1)$ is $-c\bar h_1$; so $A=B_1\times B_1$ with the action $(\iota_1,\bar\iota_1)$ and the polarization $\lambda_1\times c\lambda_1$, $c\in\Z_{>0}$, has determinant $-c^3(\det h_1)^2\equiv-c$, which is split for $c=1$ and satisfies (c) for $c=2$. This is why the theorem asks for one polarization with (a)--(c).
\end{remark}

Besides the arguments of this note and results cited where they are used, the main published inputs are Schoen's theorem on Hodge classes of generalized Prym varieties \cite[Theorem~2.0, Corollary~3.1]{Sc88}, Shioda's results on Fermat varieties \cite{Sh79}, and the Lefschetz standard conjecture for abelian varieties \cite{Li68,Kl68}. The proof is computer-assisted in two ways: exact computations in GAP \cite{GAP26} and Python, and a rank certificate in ball arithmetic \cite{Jo17}, whose last step is the evaluation of a $9\times9$ determinant. Appendix~\ref{app:comp} describes both.

\subsection*{Use of large language models and status of the proofs}
This note was produced by large language models, instances of the Claude models of Anthropic running as autonomous agents, in October 2026. They found the construction, wrote the proofs and the programs of Appendix~\ref{app:comp}, ran the computations and wrote the text. The arguments were checked only by other instances of the same models, acting as referees and recomputing the numbers with programs of their own; such checks may share the blind spots of the models that wrote the proofs. No human expert has checked the proofs. The steps we regard as least secure are the application of Theorem~\ref{thm:fermatcone} to the large subcovers of Table~\ref{tab:subcovers}, the rank certificate of Section~\ref{sec:dominance}, and the use of the character table and subgroup data of $G_{32}$ computed by GAP.

While this work was in progress, the models read the statements of the preprint \cite{OA26a} and the constructions used in its proofs, but not the proofs themselves. That suitably branched covers of $\PP^1$ with a primitive complex reflection group can have isotypic parts with the dimension and signature of Weil sixfolds was observed before that reading. The plan of obtaining the Weil classes from the determinant lines of eigenspaces of cyclic subcovers, with \cite[Lemma~3.4]{OA26a} as the intended input for these lines, combined by a contraction under an integrality condition on multiplicity vectors, was formulated during it. The choice of $G_{32}$ and of the branching type, the relation of Proposition~\ref{prop:relation}, the correspondence in $\C[G]$, the dominance proof and the proof of Theorem~\ref{thm:fermatcone} came afterwards; Theorem~\ref{thm:fermatcone} was written from a summary of the statement of \cite[Lemma~3.4]{OA26a} and of the construction in its proof (Remark~\ref{rem:openai}). No result of \cite{OA26a,OA26b,OA26c} is used. The author and the models learned of the preprint \cite{Sev26a} on 18 October 2026, after the proof and the first versions of this note were complete.

The note has not been refereed. It is made public together with this account of how it was produced and checked, and if an error is found, a correction will be posted.

\subsection*{Code availability}
The programs for the computations of Appendix~\ref{app:comp}, with the tuple of Appendix~\ref{app:tuple} and the data of Tables~\ref{tab:subcovers} and~\ref{tab:characters}, are available under the MIT licence at\linebreak \url{https://github.com/ahippelainen/weil-nonsplit-abelian-sixfolds-public}.

\subsection*{Conventions}
From here on, $K=\Q(\zeta)$ with $\zeta=e^{2\pi i/6}$, so that $K=\Q(\sqrt{-3})$ and $\zeta^2=e^{2\pi i/3}$, and $\zeta_m=e^{2\pi i/m}$. Cohomology has rational coefficients unless other coefficients are written. For a smooth projective variety $S$, $\Alg^k(S)_\Q\subset H^{2k}(S,\Q)$ is the span of the classes of algebraic cycles of codimension $k$ and $\Alg(S)_\Q=\bigoplus_k\Alg^k(S)_\Q$; a complex class lies in $\Alg(S)_\Q\otimes\C$ if it is a complex linear combination of algebraic classes. This space is stable under complex conjugation, and $(\Alg(S)_\Q\otimes\C)\cap H^*(S,\Q)=\Alg(S)_\Q$. A finite group acting on a variety acts on its cohomology and on functions by $g\cdot x=(g^{-1})^*x$, except in Sections~\ref{sec:fermat} and~\ref{sec:fermatcone}, where groups act by pullback. For a finite group $G$ acting on a curve $C$ and an irreducible complex representation $\rho'$ of $G$ we put $M_{\rho'}=\Hom_G(\rho',H^1(C,\C))$, so that $H^1(C,\C)=\bigoplus_{\rho'}\rho'\otimes M_{\rho'}$; for a subgroup $H$ and a character $\psi$ of $H$, a superscript $(H,\psi)$ denotes the subspace on which $H$ acts through $\psi$. We write $\omega_C$ for the canonical sheaf of a smooth curve and for the dualizing sheaf of a nodal curve. Section~\ref{sec:fermatcone} has its own notation for a single cyclic cover, and Sections~\ref{sec:member} and~\ref{sec:dominance} introduce auxiliary letters that are used only there.

\subsection*{The method}
Let $G=G_{32}$ be the complex reflection group of order $155520$, number $32$ in the list of Shephard and Todd \cite{ST54}, let $\rho\colon G\to\mathrm{GL}_4(K)$ be its reflection representation, and let $V_\rho$ be $\rho$ viewed as a $\Q[G]$-module, so that $\End_{\Q[G]}(V_\rho)=K$. For a $G$-cover $C\to\PP^1$ the space
\begin{equation}\label{eq:BCintro}
B_C=\Hom_{\Q[G]}\big(V_\rho,H^1(C,\Q)\big)
\end{equation}
is the first cohomology of an abelian variety $A_C$ with an action of $K$, defined up to isogeny. For covers branched at thirteen points whose local monodromies are six reflections of determinant $\zeta^2$, six of determinant $\zeta^4$ and one involution with a two-dimensional $(-1)$-eigenspace, $A_C$ is a sixfold of Weil type of signature $(3,3)$ (Lemma~\ref{lem:BC}). We fix the Hurwitz component $\Hc$ of such covers given by the tuple of Appendix~\ref{app:tuple} and show by an exact computation that $\det h\equiv-2$ on all of $\Hc$ (Proposition~\ref{prop:det}).

The Weil classes of $A_C$ are reached through cyclic subcovers. For a subgroup $H\le G$ that contains the centre $Z(G)$ and a character $\psi$ of $H$ that agrees on $Z(G)$ with the central character of $\rho$, the cover $C/\ker\psi\to C/H$, the \emph{cyclic subcover} of $(H,\psi)$, has cyclic group $H/\ker\psi$, and the eigenspace of $\psi$ in the first cohomology of $C/\ker\psi$, pulled back to $C$, is $W_{H,\psi}=\bigoplus_{\rho'}\rho'^{(H,\psi)}\otimes M_{\rho'}$. Its multiplicity vector $v_{H,\psi}=(\dim\rho'^{(H,\psi)})_{\rho'}$ is indexed by the fourteen irreducible representations $\rho'$ with the central character of $\rho$. We find eleven pairs $(H_j,\psi_j)$ and signs $c_j$ with
\begin{equation}\label{eq:relationintro}
e_\rho=\sum_{j=1}^{11}c_j\,v_{H_j,\psi_j}\ ,
\end{equation}
where $e_\rho$ is the indicator vector of $\rho$ (Proposition~\ref{prop:relation} and Tables~\ref{tab:subcovers}, \ref{tab:characters}). Eight of the subcovers are ramified. For them, Theorem~\ref{thm:fermatcone}, which we prove for cyclic covers of curves of degree $m\ge3$ with any base genus, $r\ge3$ branch points and fully paired branching data (Section~\ref{sec:fermat}), shows that the top exterior power $\Lambda_j$ of $W_j=W_{H_j,\psi_j}$, its determinant line, is a complex combination of algebraic classes on the Jacobian $J(C)$; for the three \'etale subcovers this is Schoen's theorem \cite{Sc88}. By \eqref{eq:relationintro}, for $0\ne w'\in\rho$ there is a matrix $\Psi$ with entries in $\C[G]$ that maps $U_+=\bigoplus_{c_j=+1}W_j$, placed in seven copies of $J(C)$, isomorphically onto $(w'\otimes M_\rho)\oplus U_-$, placed in five further copies, with $U_-=\bigoplus_{c_j=-1}W_j$. Complex combinations of homomorphisms of abelian varieties realize $\Psi$ on cohomology, and on top exterior powers
\begin{equation}\label{eq:keyintro}
\textstyle\bigwedge\Psi^*\big(\bigwedge U_+\big)=\det\big(\Psi^*|_{U_+}\big)\cdot\Lambda_{w'}\otimes\Lambda_-\ ,\qquad\Lambda_{w'}=\bigwedge^6(w'\otimes M_\rho)\ ,\quad\Lambda_-=\bigwedge U_-\ .
\end{equation}
Contracting with the complex conjugate of the algebraic class $\Lambda_-$ and a power of a polarization isolates $\Lambda_{w'}$, and the rational Weil classes of $A_C$ follow, for every member of $\Hc$ (Theorem~\ref{thm:member}).

A degeneration to an admissible cover and a ball-arithmetic evaluation of a $9\times9$ minor of a limit of the codifferential show that the period map of $\Hc$ has rank $9$ (Theorem~\ref{thm:dominance}). Since the Shimura variety of these sixfolds has dimension $9$, the family dominates it, and specialization, isogenies and Landherr's theorem reach every sixfold of Theorem~\ref{thm:main} (Section~\ref{sec:proof}).

Section~\ref{sec:prelim} collects preliminaries, Section~\ref{sec:g32} defines the family and computes its determinant, Section~\ref{sec:fermatcone} proves Theorem~\ref{thm:fermatcone}, Section~\ref{sec:member} proves algebraicity on every member of the family, Section~\ref{sec:dominance} proves dominance, and Section~\ref{sec:proof} proves Theorem~\ref{thm:main}. Appendix~\ref{app:comp} describes the computations and Appendix~\ref{app:tuple} gives the tuple.

\subsection*{What is new}
Theorem~\ref{thm:main} was claimed first in the preprint \cite{Sev26a}. The proof in this note was obtained independently of \cite{Sev26a} and completed before it appeared. Both use the $\rho$-isotypic factors of $G_{32}$-covers of $\PP^1$ with the same branching type, and the two routes differ in the supply of Weil classes and in the proof of dominance. In \cite{Sev26a} the Weil classes come from Schoen's algebraic classes on fifty-one cyclic quotients, chosen by an integral identity among characters and combined by correspondences given by Lefschetz classes through a theorem of Milne, and dominance is shown by an exact computation: along an explicit isomonodromic deformation of an explicit cover, a $9\times9$ minor of the codifferential of the period map has a non-zero Taylor coefficient of order seven. Here eleven cyclic subcovers are combined through a signed integral relation among their multiplicity vectors, realized by correspondences with coefficients in $\C[G]$ and a contraction (Section~\ref{sec:member}); Theorem~\ref{thm:fermatcone} gives a complete proof for the eight ramified subcovers, all of degree $6$ or $12$, which the printed proof of Schoen's Lemma~2.8 in \cite{Sc88} does not reach, and for which his later paper \cite{Sc89} sketches a different argument (Remark~\ref{rem:schoen}); and dominance is proved by a degeneration to a boundary point with a ball-arithmetic certificate (Section~\ref{sec:dominance}). The current version of \cite{Sev26a} also gives a different proof of Schoen's Lemma~2.8 (Remark~\ref{rem:schoen}). We have not checked the proof of \cite{Sev26a}. Kani and Rosen derive isogenies between products of Jacobians of quotient curves from relations among idempotents of $\Q[G]$ \cite{KR89}; here the characters are twisted by linear characters $\psi$, and the relation serves to extract a determinant line rather than an isogeny. Van Geemen and Verra applied Schoen's cyclic theorem to a cyclic subcover of a quaternionic \'etale cover \cite[Corollary~4.10]{vGV03}, and the tools of \cite{OA26a} include factorizations of determinant lines across direct sums and contractions of paired determinants, for abelian covers. Theorem~\ref{thm:fermatcone} follows Schoen's approach \cite{Sc88,Sc89}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Hermitian forms}\label{sec:hermitian}
A Hermitian form $h$ on a finite-dimensional $K$-vector space $V$ is $K$-linear in the first variable and satisfies $h(y,x)=\overline{h(x,y)}$. Its determinant $\det h$ is the class in $\Q^\times/\Nm K^\times$ of the determinant of a Gram matrix; a change of basis multiplies the Gram determinant by a norm, and rescaling $h$ by $c\in\Q^\times$ multiplies it by $c^{\dim V}$. A form of dimension $2n$ is \emph{split} if $V$ has a totally isotropic subspace of dimension $n$. Landherr's theorem \cite{La36}, in the form of \cite[Proposition~4.1, Corollary~4.2]{De82}, says that $(V,h)$ is determined up to isometry by its dimension, its signature and $\det h$, and that a form of dimension $2n$ is split if and only if it has signature $(n,n)$ and $\det h\equiv(-1)^n$. Deligne and Markman call the class $\det h$ the discriminant \cite{De82,Ma25}, so the sixfolds of Theorem~\ref{thm:main} are those of discriminant $-2$ in their terms. Norms from $K$ are positive and have even valuation at the prime $2$, which is inert in $K$; so neither $2$ nor $-2$ is a norm, and a form with $\det h\equiv-2$ is not split.

\subsection{Weil type}\label{sec:weiltype}
Let $A$ be an abelian variety of dimension $2n$ with a homomorphism $\iota\colon K\to\End(A)\otimes\Q$ and a polarization $\lambda$ with Riemann form $E$ on $H^1(A,\Q)$. We normalize the complex structure $J$ of $H^1(A,\R)$ given by the Hodge decomposition and the sign of $E$ so that $E(x,Jx)>0$ for $x\ne0$. The triple $(A,\iota,\lambda)$ is \emph{of Weil type of signature $(n,n)$} if the Rosati involution restricts to complex conjugation on $K$, that is, $E(ax,y)=E(x,\bar ay)$ for $a\in K$, and both eigenspaces of $\iota(\sqrt{-3})$ on $H^{1,0}(A)$ have dimension $n$. There is then a unique Hermitian form $h_\lambda$ on the $K$-vector space $H^1(A,\Q)$ with $E=\Tr_{K/\Q}(\sqrt{-3}\,h_\lambda)$, and by the Riemann relations it has signature $(n,n)$. Let $H^1(A,\C)_\pm$ be the subspaces on which $\iota(\sqrt{-3})$ acts by $\pm\sqrt{-3}$. They are exchanged by complex conjugation, so the sum of the lines $\bigwedge^{2n}H^1(A,\C)_+$ and $\bigwedge^{2n}H^1(A,\C)_-$ is the complexification of a two-dimensional subspace $\HW(A,\iota)\subset H^{2n}(A,\Q)$, which is $\bigwedge^{2n}_KH^1(A,\Q)$. Each $H^1(A,\C)_\pm$ has Hodge numbers $(n,n)$, so both lines have type $(n,n)$ and $\HW(A,\iota)$ consists of Hodge classes \cite{We79}.

\begin{lemma}\label{lem:isogeny}
Let $f\colon A\to A'$ be an isogeny with $f\circ\iota(a)=\iota'(a)\circ f$ for $a\in K$. Then $\HW(A,\iota)$ consists of algebraic classes if and only if $\HW(A',\iota')$ does.
\end{lemma}

\begin{proof}
The map $f^*\colon H^1(A',\Q)\to H^1(A,\Q)$ is a $K$-linear isomorphism of Hodge structures, so $\bigwedge^{2n}f^*$ maps $\HW(A',\iota')$ onto $\HW(A,\iota)$. Since $f^*$ and $f_*$ preserve algebraic classes and $f_*f^*$ is multiplication by $\deg f$, the claim follows.
\end{proof}

For a Hermitian space $(V,h)$ over $K$ of dimension $6$ and signature $(3,3)$, with $E=\Tr_{K/\Q}(\sqrt{-3}\,h)$, let $\Df$ be the set of complex structures $J$ on $V\otimes\R$ that commute with $K$, preserve $E$ and satisfy $E(x,Jx)>0$ for $x\ne0$. It is a connected Hermitian symmetric domain of dimension $9$, isomorphic to $U(3,3)/(U(3)\times U(3))$. A point of $\Df$ is determined by the $3$-dimensional subspace $F^1$ of type $(1,0)$ in the eigenspace $V\otimes_K\C$ of one embedding of $K$, and the tangent space of $\Df$ there is $\Hom(F^1,V\otimes_K\C/F^1)$.

\subsection{Standard facts}\label{sec:facts}
We use the following standard facts; \ref{T:hurwitz} and \ref{T:semicont} we state without reference or proof.
\begin{enumerate}[label=(T\arabic*)]
\item\label{T:hurwitz} For a finite group $G$ and $r\ge3$, the $G$-covers of $\PP^1$ branched at $r$ points, up to isomorphism, form a finite topological covering of the configuration space of $r$ distinct unordered points of $\PP^1$. Its fibre over a configuration is the set of tuples up to simultaneous conjugation, and its monodromy is the action of the braid group. By Riemann's existence theorem it is a smooth quasi-projective variety, finite \'etale over the configuration space, so each Hurwitz component is a smooth irreducible quasi-projective variety of dimension $r$, on which $\mathrm{PGL}_2$ acts.
\item\label{T:griffiths} For a smooth family of curves, the differential of the period map along a tangent vector $\partial$ is cup product with the Kodaira--Spencer class $\KS(\partial)\in H^1(C,T_C)$, as a map $F^1H^1(C)\to H^1(C)/F^1$, and $E_C(\KS(\partial)\cup\phi,\eta)=\pm\langle\KS(\partial),\phi\eta\rangle$ for $\phi,\eta\in H^0(\omega_C)$, with the cup-product form $E_C$ on $H^1(C)$, the Serre duality pairing $H^1(C,T_C)\times H^0(\omega_C^{\otimes2})\to\C$ and a universal sign; see e.g.\ \cite{CFG15}.
\item\label{T:grauert} For a flat proper family of nodal curves over a reduced base with $h^0(\omega)$ constant on the fibres, $\pi_*\omega_{\mathcal C/\Delta}$ is locally free and commutes with base change \cite{Gr60}; see e.g.\ \cite{Te15}.
\item\label{T:rosenlicht} On a nodal curve, the sections of the dualizing sheaf, the \emph{Rosenlicht differentials}, are the meromorphic differentials on the normalization with at most simple poles at the preimages of the nodes and opposite residues on the two branches; see e.g.\ \cite{Wo13}.
\item\label{T:moving} For a family of $G$-covers of $\PP^1$ in which the branch point $x_i$ moves, and a $G$-invariant quadratic differential $q=\pi^*(f(x)\,dx^2)$ on $C$, $\langle\KS(\partial_{x_i}),q\rangle=c_{\KS}\Res_{x=x_i}f(x)\,dx$, with a constant $c_{\KS}\ne0$ that does not depend on $i$. Indeed, $\KS(\partial_{x_i})$ is represented on small discs around the preimages of $x_i$ by the lift of $\partial_x$, and at each of the $|G|/e$ preimages, $e$ the ramification index, the residue of the lift of $\partial_x$ contracted with $q$ is $e\Res_{x=x_i}f(x)\,dx$. For the opening of a node the analogous formula is \cite[Lemma~4]{Wo13}.
\item\label{T:dehn} The monodromy of the plumbing $zz'=t$ around $t=0$ is the Dehn twist about the vanishing circle, the case of dimension one of the Picard--Lefschetz formula; see e.g.\ \cite{Sm99,BS25}. A Dehn twist about a circle $\delta$ acts on $H_1$ by $a\mapsto a+(a\cdot\delta)\,\delta$, with the intersection number $a\cdot\delta$, in the conventions of \cite{Sm99}; see e.g.\ \cite{LM12}. By Poincar\'e duality it acts on $H^1$ by $u\mapsto u+N_\delta u$ with $N_\delta u=\pm\big(\int_\delta u\big)\,\delta^\vee$, where $\delta^\vee\in H^1$ is the class with $E_C(\delta^\vee,u')=\int_\delta u'$, so that $E_C(N_\delta u,u')=\pm\int_\delta u\int_\delta u'$, with a universal sign.
\item\label{T:semicont} The rank of a holomorphic family of matrices does not drop under small deformations of the parameter; the rank of a composite of holomorphic maps is at most the rank of each factor.
\end{enumerate}

\subsection{Covers of curves}\label{sec:covers}
Paths are composed from left to right: $\ell\ell'$ is $\ell$ followed by $\ell'$. For a local system $\mathcal F$ on a connected space with base point $b$, a loop $\ell$ at $b$ acts on the stalk $\mathcal F_b$ by transport along $\ell^{-1}$; this makes $\mathcal F_b$ a left module over the fundamental group, and $\mathcal F\mapsto\mathcal F_b$ is an equivalence between local systems and such modules. For real points $x_1<\dots<x_r$ of $\PP^1$ and $U=\PP^1\setminus\{x_1,\dots,x_r\}$ we take the base point $b$ in the upper half-plane and loops $\ell_1,\dots,\ell_r$, where $\ell_i$ crosses the real line first in $(x_{i-1},x_i)$ and then in $(x_i,x_{i+1})$, so that it encircles $x_i$ once counterclockwise; then $\pi_1(U,b)$ is generated by the $\ell_i$ with the single relation $\ell_1\cdots\ell_r=1$ (see e.g.\ \cite{DW06}, whose conventions we follow).

For a finite group $G$, a \emph{$G$-cover} of $\PP^1$ is a smooth projective connected curve $C$ with a faithful action of $G$ such that $C/G=\PP^1$; let $\pi\colon C\to\PP^1$ be the quotient map, branched at $x_1,\dots,x_r$, and $\pi^\circ$ its restriction over $U$. The stalk of $\pi^\circ_*\C$ at $b$ is the space of functions on $\pi^{-1}(b)$. After the choice of a point over $b$, which identifies $\pi^{-1}(b)$ with $G$, the group $G$ acts by $(g\cdot F)(g')=F(g^{-1}g')$, and $\pi_1(U,b)$ acts by an action that commutes with it, hence by right translations: $(\ell\cdot F)(g')=F(g'\gamma_C(\ell))$ for a homomorphism $\gamma_C\colon\pi_1(U,b)\to G$, determined by the cover up to conjugation. We call $(\gamma_C(\ell_1),\dots,\gamma_C(\ell_r))$ the \emph{tuple} of the cover; its entries are non-trivial, generate $G$ and have product $1$. As the branch points move, the braid group acts on tuples, and a \emph{Hurwitz component} is a connected component of the space of covers \ref{T:hurwitz}.

For an irreducible representation $\rho'$ of $G$, the local system $\Hom_G(\rho',\pi^\circ_*\C)$ on $U$ corresponds to the module $\rho'^\vee$ with $\ell$ acting by $\rho'^\vee(\gamma_C(\ell))$: an equivariant map $\Upsilon\colon\rho'\to\mathrm{Map}(G,\C)$ is determined by $a=\Upsilon(\cdot)(1)\in\rho'^\vee$, through $\Upsilon(v)(g')=a(g'^{-1}v)$, and $(\ell\cdot\Upsilon)(\cdot)(1)=a(\gamma_C(\ell)^{-1}\,\cdot\,)=\rho'^\vee(\gamma_C(\ell))a$. Since $\pi$ is finite, $\pi_*\C=j_*\pi^\circ_*\C$ for the inclusion $j\colon U\to\PP^1$, and so $M_{\rho'}=H^1(\PP^1,j_*\Hom_G(\rho',\pi^\circ_*\C))$.

For $\rho'\ne1$ the Chevalley--Weil formula gives
\begin{equation}\label{eq:CW}
\dim M_{\rho'}=(r-2)\dim\rho'-\sum_{i=1}^r\dim\Fix(\gamma_i|_{\rho'})\ ,
\end{equation}
where $(\gamma_1,\dots,\gamma_r)$ is the tuple of the cover, and the Hodge numbers $h^{1,0}$, $h^{0,1}$ of $M_{\rho'}$ are the two numbers
\begin{equation}\label{eq:CWhodge}
-\dim\rho'+\sum_{i=1}^r\sum_k\tau_{ik}\ ,\qquad-\dim\rho'+\sum_{i=1}^r\sum_k(1-\tau_{ik})\ ,
\end{equation}
where $e^{2\pi i\tau_{ik}}$, $0<\tau_{ik}<1$, runs over the eigenvalues $\ne1$ of $\gamma_i$ on $\rho'$ \cite{CW34}; see e.g.\ \cite[Theorem~2.10]{FGP15}. For a connected cyclic cover $X\to Y$ of a curve of genus $g$ with group $\mu_m=\langle\sigma\rangle$, branched at $r$ points $b_1,\dots,b_r$ with local monodromies $\sigma^{a_1},\dots,\sigma^{a_r}$, and a character $\chi\ne1$ of $\mu_m$ with $\chi(\sigma)=\zeta_m^k$, the subspace of $H^1(X,\C)$ on which $\sigma^*$ acts by $\chi(\sigma)$ has dimension $2g-2+\#\{i:ka_i\not\equiv0\bmod m\}$, and its Hodge numbers are the two numbers $g-1+\sum_i\langle ka_i/m\rangle$ and $g-1+\sum_i\langle-ka_i/m\rangle$, where $\langle\cdot\rangle$ is the fractional part \cite{CW34}. We include a proof. The part $\mathcal O_\chi$ of the direct image of $\mathcal O_X$ on $Y$ on which $\sigma^*$ acts by $\chi(\sigma)$ is a line bundle on $Y$ with $H^0(Y,\mathcal O_\chi)=0$, since $\chi\ne1$ and $H^0(X,\mathcal O_X)$ consists of the constants. The product $\mathcal O_\chi^{\otimes m}\to\mathcal O_Y$ is injective and an isomorphism away from the branch points, and it vanishes at $b_i$ to order $m\langle\pm ka_i/m\rangle$, with a sign fixed by the conventions and the same for all $i$, as one sees on a disc over $b_i$ with a coordinate $w$ such that $w^e$, $e$ the order of $\sigma^{a_i}$, is a coordinate of $Y$ at $b_i$ and $\sigma^{a_i}$, the local monodromy at $b_i$, multiplies $w$ by $\zeta_e^{\pm1}$, with this sign. So $\deg\mathcal O_\chi=-\sum_i\langle\pm ka_i/m\rangle$, and by Riemann--Roch the part of $H^{0,1}(X)=H^1(X,\mathcal O_X)$ on which $\sigma^*$ acts by $\chi(\sigma)$, which is $H^1(Y,\mathcal O_\chi)$ since $X\to Y$ is finite, has dimension $g-1+\sum_i\langle\pm ka_i/m\rangle$. Complex conjugation maps the part of $H^{1,0}(X)$ on which $\sigma^*$ acts by $\chi(\sigma)$ onto the part of $H^{0,1}(X)$ on which it acts by $\overline{\chi(\sigma)}$, and $\langle y\rangle+\langle-y\rangle$ is $1$ for $y\notin\Z$ and $0$ for $y\in\Z$. We use these Hodge-number formulas only in cases where the two numbers are equal, so it does not matter which of them is $h^{1,0}$.

For a tuple $\gamma=(\gamma_1,\dots,\gamma_r)$ in $\mathrm{GL}_4(K)$ with product $1$, let $L_\gamma$ be the local system of $K$-vector spaces of rank $4$ on $U$ corresponding to the module $K^4$ with $\ell_i$ acting by $\gamma_i$. Its \emph{parabolic cohomology} is $H^1_{\mathrm{par}}=H^1(\PP^1,j_*L_\gamma)$. The group $H^1(U,L_\gamma)$ is the cohomology of the group $\pi_1(U,b)$ with coefficients in $K^4$, and $H^1_{\mathrm{par}}$ is the subspace of classes of cocycles $u$ with $u(\ell_i)\in\Img(\gamma_i-1)$ for all $i$ (see e.g.\ \cite{DW06}, where it is stated for right modules). If $\gamma$ is the tuple of a $G$-cover with $G\subset\mathrm{GL}_4(K)$ and $\rho$ is the inclusion, then the module of $L_\gamma\otimes_K\C$ is $\rho\circ\gamma_C=(\rho^\vee)^\vee\circ\gamma_C$, so $L_\gamma\otimes_K\C\cong\Hom_G(\rho^\vee,\pi^\circ_*\C)$ and $H^1_{\mathrm{par}}\otimes_K\C\cong M_{\rho^\vee}$.

\subsection{Fermat varieties}\label{sec:fermat}
For $m\ge2$ and $s\ge0$ let $F_m^s=\{u_1^m+\dots+u_{s+2}^m=0\}\subset\PP^{s+1}$, and let $\Tf_m^s=\mu_m^{s+2}/\mu_m$, the quotient by the diagonal, act by $u_i\mapsto\zeta_m^{c_i}u_i$. A character of $\Tf_m^s$ is a vector $\alpha\in(\Z/m)^{s+2}$ with $\sum_i\alpha_i=0$, acting by $(\zeta_m^{c_i})_i\mapsto\zeta_m^{\sum_i\alpha_ic_i}$; let $H^s(F_m^s,\C)_\alpha$ be the subspace on which $\Tf_m^s$ acts through $\alpha$, and $\mathfrak A_m^s$ the set of $\alpha$ with all $\alpha_i\ne0$. By Shioda's Theorem~I \cite{Sh79}, for $\alpha\in\mathfrak A_m^s$ the space $H^*(F_m^s,\C)_\alpha$ is a line in degree $s$, since the cohomology outside the primitive middle part is spanned by powers of the hyperplane class, on which $\Tf_m^s$ acts trivially. For $s$ even let $\mathfrak C_m^s\subset\mathfrak A_m^s$ be the set of $\alpha$ with $H^s(F_m^s,\C)_\alpha\subset\Alg^{s/2}(F_m^s)_\Q\otimes\C$. Shioda proves \cite[Corollary to Theorem~II]{Sh79}: if $s,s'\ge1$ are odd, $\beta\in\mathfrak C_m^{s-1}$ and $\beta'\in\mathfrak C_m^{s'-1}$, then the concatenation $(\beta,\beta')$ lies in $\mathfrak C_m^{s+s'}$. Since this statement is unchanged when all characters are replaced by their negatives, it holds for $\mathfrak C_m^s$ as defined here. A character is \emph{fully paired} if it is a permutation of $(n_1,-n_1,\dots,n_k,-n_k)$ with all $n_i\ne0$; a tuple of elements of $\Z/m$ is fully paired in the same sense.

\begin{lemma}\label{lem:fullypaired}
Every fully paired character of length $2k$ lies in $\mathfrak C_m^{2k-2}$.
\end{lemma}

\begin{proof}
Permutations of the coordinates are automorphisms of $F_m^{2k-2}$ and permute the lines $H^{2k-2}(F_m^{2k-2},\C)_\alpha$ accordingly, so $\mathfrak C_m^{2k-2}$ is stable under permutations. For $k=1$, $F_m^0$ is a set of $m$ points and its cohomology consists of algebraic classes, so $(n_1,-n_1)\in\mathfrak C_m^0$. If $(n_1,-n_1,\dots,n_{k-1},-n_{k-1})\in\mathfrak C_m^{2k-4}$, Shioda's statement with $(s,s')=(2k-3,1)$ gives $(n_1,-n_1,\dots,n_k,-n_k)\in\mathfrak C_m^{2k-2}$.
\end{proof}

\section{The \texorpdfstring{$G_{32}$}{G32} family}\label{sec:g32}

Let $G=G_{32}$ and $\rho\colon G\to\mathrm{GL}_4(K)$ be as in the introduction. The representation $\rho$ is absolutely irreducible, since the commutant in $\mathrm{GL}_4(\C)$ of the generating tuple $\gamma$ of Appendix~\ref{app:tuple} consists of scalars (Appendix~\ref{app:comp}), and its character field is $K$, since its character takes the value $2-\zeta^2\notin\Q$ at $\gamma_1$ (Table~\ref{tab:characters}). So $V_\rho$, which is $K^4$ viewed as a $\Q[G]$-module of dimension $8$, is irreducible with $\End_{\Q[G]}(V_\rho)=K$, and $V_\rho\otimes\C=\rho\oplus\bar\rho$, where $K$ acts on $\rho$ through its inclusion in $\C$ and on $\bar\rho$ through the conjugate. A $G$-invariant Hermitian inner product identifies $\bar\rho$ with the dual $\rho^\vee$. We identify $G$ with $\rho(G)$.

Let $\gamma=(\gamma_1,\dots,\gamma_{13})$ be the tuple of Appendix~\ref{app:tuple}. It consists of twelve reflections of order $3$, those with $i\in\{2,3,4,7,8,12\}$ of determinant $\zeta^2$ and the others of determinant $\zeta^4$, and an involution $\gamma_{13}$ with $\rk(\gamma_{13}-1)=2$ in the conjugacy class of size $90$; it satisfies $\gamma_1\cdots\gamma_{13}=1$, generates $G$, and its commutant in $\mathrm{GL}_4(\C)$ consists of scalars (Appendix~\ref{app:comp}). Let $\Hc$ be the Hurwitz component of the covers with tuple $\gamma$, of dimension $13$ by \ref{T:hurwitz}, and for $C$ in $\Hc$ let $B_C$ be as in \eqref{eq:BCintro}. The field $K=\End_{\Q[G]}(V_\rho)$ acts on $B_C$ by $(af)(u)=f(au)$, and $B_C\otimes\C=M_\rho\oplus M_{\bar\rho}$, the two eigenspaces of $K$.

\begin{lemma}\label{lem:BC}
Let $C$ be in $\Hc$, let $E_C$ be the cup-product form on $H^1(C,\Q)$, let $\epsilon\in\{\pm1\}$ be the sign for which $\epsilon E_C$ is the Riemann form of the principal polarization of $J(C)$ in the normalization of Section~\ref{sec:weiltype}, and let $w\in V_\rho$ be rational and non-zero.
\begin{enumerate}[label=(\roman*)]
\item $B_C$ is a $K$-vector space of dimension $6$ and a rational Hodge structure of weight one on which $K$ acts by morphisms, and $M_\rho$, $M_{\bar\rho}$ have Hodge numbers $(3,3)$.
\item Evaluation $f\mapsto f(w)$ embeds $B_C$ into $H^1(C,\Q)$ as a sub-Hodge structure, and $E_w(f,f')=\epsilon E_C(f(w),f'(w))$ is a polarization of $B_C$ with $E_w(af,f')=E_w(f,\bar af')$ for $a\in K$.
\item The Hermitian form $h_w$ of $E_w$ has signature $(3,3)$, and it is invariant under the monodromy of $B_C$ along loops in $\Hc$.
\end{enumerate}
So the abelian variety $A_C$ with $H^1(A_C,\Q)=B_C$, with this action of $K$ and the polarization $E_w$, is of Weil type of signature $(3,3)$.
\end{lemma}

\begin{proof}
By \eqref{eq:CW}, $\dim M_\rho=11\cdot4-(12\cdot3+2)=6$. A reflection of determinant $\zeta^2$ has the eigenvalue $e^{2\pi i/3}$ on $\rho$, one of determinant $\zeta^4$ has $e^{4\pi i/3}$, and $\gamma_{13}$ has $-1$ twice, so both numbers \eqref{eq:CWhodge} equal $-4+6\cdot\frac13+6\cdot\frac23+2\cdot\frac12=3$; the same holds for $\bar\rho$. Since $B_C\otimes\C=M_\rho\oplus M_{\bar\rho}$ has dimension $12$, $\dim_KB_C=6$, which gives (i), the Hodge structure being induced from $H^1(C,\Q)$.

If $f(w)=0$, then $\ker f$ is a non-zero $\Q[G]$-submodule of the irreducible $V_\rho$, so $f=0$; hence evaluation at $w$ is injective, and its image is a sub-Hodge structure. The restriction of the polarization $\epsilon E_C$ of $J(C)$ to it is a polarization. For fixed $f,f'$ the bilinear form $(u,u')\mapsto E_C(f(u),f'(u'))$ on $V_\rho$ is $G$-invariant, so it equals $\langle bu,u'\rangle_0$ for some $b\in K$, where $\langle\cdot,\cdot\rangle_0$ is a fixed $G$-invariant positive definite symmetric form on $V_\rho$. The adjoint for $\langle\cdot,\cdot\rangle_0$ is a positive involution of the imaginary quadratic field $K$, hence complex conjugation, and so $E_w(af,f')=\epsilon\langle baw,w\rangle_0=\epsilon\langle bw,\bar aw\rangle_0=E_w(f,\bar af')$. This proves (ii), and the signature in (iii) follows from (i) as in Section~\ref{sec:weiltype}. The monodromy of $H^1(C,\Q)$ along loops in $\Hc$ preserves $E_C$ and commutes with $G$, up to the automorphisms of the covers, which are the elements of $Z(G)$ and act on $B_C$ by scalars in $\mu_6\subset K$; such scalars preserve $h_w$.
\end{proof}

\begin{proposition}[computer-assisted]\label{prop:det}
For every $C$ in $\Hc$ and every rational $w\ne0$, $\det h_w\equiv-2\bmod\Nm K^\times$. In particular $h_w$ is not split.
\end{proposition}

\begin{proof}
Since $\Hc$ is connected and $h_w$ is invariant under the monodromy (Lemma~\ref{lem:BC}(iii)), the class of $\det h_w$ is constant on $\Hc$, so we may take $C$ with real branch points $x_1<\dots<x_{13}$ and $\gamma_C(\ell_i)=\gamma_i$. Let $\pi\colon C\to\PP^1$ be the quotient map. By Section~\ref{sec:covers}, $B_C=H^1(\PP^1,j_*\Msys)$ for the local system $\Msys=\Hom_{\Q[G]}(V_\rho,\pi^\circ_*\Q)$ of $K$-vector spaces of rank $4$ on $U$, with $K$ acting through $V_\rho$. The summand of $\Msys\otimes_\Q\C$ on which $K$ acts through its inclusion in $\C$ is $\Hom_G(\rho,\pi^\circ_*\C)$, whose module is $\rho^\vee\circ\gamma_C\cong\bar\rho\circ\gamma_C$, the complex conjugate of the module $\rho\circ\gamma_C$ of $L_\gamma\otimes_K\C$. So $\Msys$ and the local system $\bar L_\gamma$, which is $L_\gamma$ with $K$ acting through complex conjugation, become isomorphic after $\otimes_K\C$. Since the commutant of $\gamma$ consists of scalars, $\Hom_K(\Msys,\bar L_\gamma)$ is a line over $K$, and its non-zero elements are isomorphisms. This gives a $K$-antilinear isomorphism $\tau\colon B_C\to H^1_{\mathrm{par}}$, the parabolic cohomology of $L_\gamma$.

A cocycle $u$ is determined by $u_i=u(\ell_i)\in K^4$, subject to $\sum_i\gamma_1\cdots\gamma_{i-1}u_i=0$, and it is parabolic if $u_i\in\Img(\gamma_i-1)$ for all $i$; the coboundaries are $((\gamma_i-1)v)_i$, $v\in K^4$. The braid generator $\sigma_j$ acts on $\pi_1(U,b)$ by Artin's automorphism $\ell_j\mapsto\ell_j\ell_{j+1}\ell_j^{-1}$, $\ell_{j+1}\mapsto\ell_j$, on tuples by $(\gamma_j,\gamma_{j+1})\mapsto(\gamma_j\gamma_{j+1}\gamma_j^{-1},\gamma_j)$, and on cocycles, by pullback, by
\begin{equation}\label{eq:braidcocycle}
u_j\mapsto u_j+\gamma_ju_{j+1}-\gamma_j\gamma_{j+1}\gamma_j^{-1}u_j\ ,\qquad u_{j+1}\mapsto u_j\ ,
\end{equation}
the other $u_i$ being unchanged. Whether $\sigma_j$ corresponds to a half-twist or to its inverse is immaterial below. For a braid $\beta$ that fixes $\gamma$, let $A_\beta$ be the map induced on $H^1_{\mathrm{par}}$. By \cite{DW06}, applied to the local systems $\Msys$ of the covers along the corresponding loop in $\Hc$, $\tau$ carries the monodromy of $B_C$ along this loop to $c_\beta A_\beta$, where $c_\beta$ comes from an element of $\mathrm{GL}_4$ that commutes with all $\gamma_i$, hence is a scalar. The monodromy preserves the lattice $\Hom_{\Z[G]}(L_\rho,H^1(C,\Z))$ for a $G$-stable lattice $L_\rho\subset V_\rho$, so the norm of its determinant over $K$ is $\pm1$ and the determinant has absolute value $1$.

For a braid $\beta$ and an index $j$, let $k\ge1$ be minimal such that $\sigma_j^k$ fixes the pair in positions $j,j+1$ of the tuple obtained from $\gamma$ by $\beta$; then $\beta$, followed by $\sigma_j^k$ and by $\beta^{-1}$, fixes $\gamma$. For $67$ such braids with $A_\beta\ne1$, the space of sesquilinear forms $\Omega$ on $H^1_{\mathrm{par}}$ with $A_\beta^*\Omega A_\beta=\Omega$ for all $67$ is one-dimensional over $K$, spanned by a Hermitian form $\Omega_0$ of signature $(3,3)$ and, in the basis of Appendix~\ref{app:comp}, determinant $-128=-2\cdot8^2$. Since $A_\beta$ preserves the non-degenerate form $\Omega_0$, $|\det A_\beta|=1$, and so $|c_\beta|=1$. The form $h'(x,y)=\overline{h_w(\tau^{-1}x,\tau^{-1}y)}$ on $H^1_{\mathrm{par}}$ is Hermitian and invariant under the monodromy (Lemma~\ref{lem:BC}), hence under the $A_\beta$, so $h'=c_0\Omega_0$ with $c_0\in K^\times$, and $c_0\in\Q^\times$ because both forms are Hermitian. Its determinant is the complex conjugate of the rational number $\det h_w$, so $\det h_w\equiv c_0^6\cdot(-128)\equiv-2$.
\end{proof}

\section{Determinant lines of cyclic covers}\label{sec:fermatcone}

This section proves that, for a cyclic cover of curves with fully paired branching data, the top exterior power of a faithful eigenspace of $H^1$, its determinant line, is a complex combination of algebraic classes on the Jacobian. The mechanism goes back to Schoen: the eigenspace is carried by a quotient of a self-product of the curve, whose relevant cohomology lives on one fibre of an Abel--Jacobi map \cite{Sc88}. That fibre is a cone over a quotient of a Fermat variety, which brings in the cyclic covers of projective space branched along hyperplanes studied in \cite{Sc89}. We give a proof uniform in the degree $m\ge3$, the genus of the base and the number $r\ge3$ of branch points, and compare it with Schoen's in Remark~\ref{rem:schoen}.

Throughout this section, $Y$ is a smooth projective curve of genus $g\ge0$ and $\pi\colon X\to Y$ is a connected Galois cover with group $\mu_m=\langle\sigma\rangle$, $m\ge3$, branched exactly over distinct points $b_1,\dots,b_r$, $r\ge3$, with local monodromy $\sigma^{a_i}$ at $b_i$, $a_i\in\Z/m\setminus\{0\}$, so that $\sum_ia_i=0$. Let $\psi$ be the character of $\mu_m$ with $\psi(\sigma)=\zeta_m$. A subscript $\psi$ on the cohomology of a variety with an action of $\mu_m$, or on a sheaf with such an action, denotes the part on which $\sigma$ acts through $\psi$. Let $W_\psi=H^1(X,\C)_\psi$, of dimension $d=2g-2+r$ (Section~\ref{sec:covers}). Put $e=\gcd(m,a_1,\dots,a_r)$, $m'=m/e$, $a'_i=a_i/e\in\Z/m'$, and $\alpha'=(a'_1,\dots,a'_r)\in\mathfrak A_{m'}^{r-2}$. We identify $H^1(X)$ with $H^1(J(X))$, so that $\Lambda_\psi=\bigwedge^dW_\psi$ is a line in $H^d(J(X),\C)$.

\begin{theorem}\label{thm:fermatcone}
In this setting the following hold.
\begin{enumerate}[label=(\alph*)]
\item Suppose that $r$ is even. If $\alpha'$ lies in $\mathfrak C_{m'}^{r-2}$, then $\Lambda_\psi\subset\Alg^{d/2}(J(X))_\Q\otimes\C$.
\item If $(a_1,\dots,a_r)$ is fully paired, then $r$ is even, the hypothesis of (a) holds for every faithful character $\psi^t$, $t\in(\Z/m)^\times$, every $H^1(X,\C)_{\psi^t}$ has Hodge numbers $(d/2,d/2)$, and the subspace of $H^d(J(X),\Q)$ whose complexification is $\bigoplus_t\bigwedge^dH^1(X,\C)_{\psi^t}$ consists of algebraic classes.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\Tc=\mu_m^d\rtimes\mathfrak S_d$ act on $X^d$, with $\mu_m$ acting through $\sigma$ in each factor and the symmetric group $\mathfrak S_d$ permuting the factors, and let $\mathcal N$ be the kernel of $\Tc\to\mu_m$, $(c,s)\mapsto\prod_jc_j$. Put $Z=X^d/\mathcal N$ with quotient map $q\colon X^d\to Z$, and let $\pi_Z\colon Z\to\Sym^dY$ be the quotient by $\Tc/\mathcal N\cong\mu_m$. For a finite group acting on a compact variety, pullback along the quotient map identifies the cohomology of the quotient with the invariants (transfer).

\emph{Step 1 (the $\psi$-part of $Z$).} By transfer and the K\"unneth formula, $H^*(Z,\C)_\psi=\bigwedge^dW_\psi$, a line in degree $d$, and $q^*$ maps it onto the line $\mathfrak l_\psi\subset H^d(X^d,\C)$ of alternating tensors in $W_\psi^{\otimes d}$. Indeed, a K\"unneth component $H^*(X)_{\chi_1}\otimes\dots\otimes H^*(X)_{\chi_d}$, with characters $\chi_j$ of $\mu_m$, is invariant under the subgroup $\{c\in\mu_m^d:\prod_jc_j=1\}$ only if all $\chi_j$ are equal; the $\mathfrak S_d$-invariants of $H^*(X)_\chi^{\otimes d}$ form its graded symmetric power; $H^0(X)$ and $H^2(X)$ carry the trivial character; and $\sigma$ in one factor acts on the $\chi$-summand by $\chi(\sigma)$, so only $\chi=\psi$ contributes to the $\psi$-part, where the graded symmetric power of the odd space $W_\psi$ is $\bigwedge^dW_\psi$.

\emph{Step 2 (the $\psi$-part of $\pi_{Z*}\C$).} Let $\Pi_i=\{D'\in\Sym^dY:D'\ge b_i\}$ and $U=\Sym^dY\setminus\bigcup_i\Pi_i$, with inclusion $j\colon U\to\Sym^dY$. Then $(\pi_{Z*}\C_Z)_\psi=j_!\Lc_\psi$ for a rank-one local system $\Lc_\psi$ on $U$ whose monodromy around each $\Pi_i$ is non-trivial. Indeed, $\Tc/\mathcal N$ acts freely over $U$: if $(c,s)$ fixes a point $P$ of $X^d$ with no coordinate over a branch point, following a cycle of $s$ shows that the $c_j$ along each cycle multiply to $1$, so $(c,s)\in\mathcal N$. Over $\Pi_i$ a point of $Z$ is represented by some $P$ with a coordinate over $b_i$, and $\sigma^{a_i}$ in that factor fixes $P$ and has non-trivial image in $\Tc/\mathcal N$; since $\psi$ is faithful, the $\psi$-part of the stalk vanishes there. Moving one point of a divisor once around $b_i$ moves its lifts by $\sigma^{a_i}$, and $\psi(\sigma^{a_i})\ne1$.

\emph{Step 3 (support on one Abel--Jacobi fibre).} Let $D=b_1+\dots+b_r$ and $\Lc_0=\omega_Y(D)$, of degree $d$. If $g=0$, then $\Sym^dY=\PP^d=|\Lc_0|$; let $g\ge1$. Since $d\ge2g-1$, the Abel--Jacobi map $\mathrm{aj}\colon\Sym^dY\to\Pic^d(Y)$ is a projective bundle with fibres $|\Lc|$. For $\Lc\not\cong\Lc_0$ of degree $d$, $\Lc(-D)$ has degree $2g-2$ and is not isomorphic to $\omega_Y$, so $h^0(\Lc(-D))=g-1=h^0(\Lc)-r$ by Riemann--Roch: the $r$ evaluations at the $b_i$ are linearly independent on $H^0(\Lc)$. Each $\Pi_i\cap|\Lc|$ is the reduced hyperplane of sections vanishing at $b_i$, so $|\Lc|\cap U\cong(\C^*)^{r-1}\times\C^{g-1}$, on which $\Lc_\psi$ is an exterior product of rank-one systems that is non-trivial on a factor $\C^*$; hence $H^*_c(|\Lc|\cap U,\Lc_\psi)=0$ by the K\"unneth formula. By proper base change $R\mathrm{aj}_*(j_!\Lc_\psi)$ is supported at the point $\Lc_0$, and
\begin{equation}\label{eq:support}
H^*(Z,\C)_\psi=H^*(\Sym^dY,j_!\Lc_\psi)\cong H^*_c(U_0,\Lc_\psi)\ ,\qquad U_0=U\cap|\Lc_0|\ .
\end{equation}

\emph{Step 4 (the special fibre is a cone over a Fermat quotient).} Sections of $\Lc_0$ are differentials with at most simple poles at the $b_i$. The residue map $H^0(\omega_Y(D))\to R=\{y\in\C^r:\sum_iy_i=0\}$ is onto, with kernel $H^0(\omega_Y)$, by the residue theorem and $h^0(\Lc_0)=g+r-1$. So after the choice of a splitting $|\Lc_0|=\PP(H^0(\omega_Y)\oplus R)$, $\Pi_i\cap|\Lc_0|=\{y_i=0\}$ (reduced), and all these hyperplanes contain the vertex $\PP(H^0(\omega_Y))\cong\PP^{g-1}$. Projection from the vertex makes $\mathcal V=|\Lc_0|\setminus\PP(H^0(\omega_Y))$ a vector bundle of rank $g$ over $\PP(R)\cong\PP^{r-2}$, and $U_0$ is its restriction to the complement $U_R\subset\PP(R)$ of the $r$ hyperplanes $\{y_i=0\}$, any $r-1$ of which are independent on $R$. Hence $\pi_1(U_0)=\pi_1(U_R)$, $H_1(U_R,\Z)=\Z^r/\Z(1,\dots,1)$ is generated by the meridians, $\Lc_\psi$ is pulled back from a rank-one system $\Lc'$ on $U_R$ with the same meridian monodromies, and by the Thom isomorphism $H^k_c(U_0,\Lc_\psi)\cong H^{k-2g}_c(U_R,\Lc')$.

Let $F=F_{m'}^{r-2}\subset\PP^{r-1}$ and $\Tf_F=\Tf_{m'}^{r-2}$, with generators $\delta_i$ (the factor $\mu_{m'}$ in position $i$, at $\zeta_{m'}$). The map $u\mapsto(u_1^{m'},\dots,u_r^{m'})$ maps $F$ onto $\PP(R)$, and the preimage $F^\circ$ of $U_R$ is a $\Tf_F$-torsor whose meridian around $\{y_i=0\}$ is $\delta_i$. Define $\varsigma\colon\Tf_F\to\mu_m$ by $\delta_i\mapsto\sigma^{a_i}$; it is well defined because $\sum_ia_i=0$, and its image is $\langle\sigma^e\rangle\cong\mu_{m'}$. The character $\alpha=\psi\circ\varsigma$ of $\Tf_F$ is the vector $\alpha'$, since $\psi(\sigma^{a_i})=\zeta_{m'}^{a'_i}$. The local system $\Lc'$ and the $\alpha$-part of the pushforward of $\C_{F^\circ}$ arise by the same construction from torsors whose meridians map to $\sigma^{a_i}$ and to $\delta_i$, with $\varsigma(\delta_i)=\sigma^{a_i}$, so $\Lc'$ is that $\alpha$-part. Points of $F$ over $\{y_i=0\}$ are fixed by the $i$-th factor $\mu_{m'}$, on which $\alpha$ is non-trivial, so
\begin{equation}\label{eq:fermatline}
H^*_c(U_R,\Lc')=H^*(F,\C)_\alpha=H^{r-2}(F,\C)_\alpha\ ,
\end{equation}
a line by Section~\ref{sec:fermat}.

\emph{Step 5 (a smooth model and a lift).} Let $Q=\PP_F(\mathcal O_F^{\oplus g}\oplus\mathcal O_F(-m'))$, the bundle of lines in $\mathcal O_F^{\oplus g}\oplus\mathcal O_F(-m')$, with projection $\varpi\colon Q\to F$ and $\xi=c_1(\mathcal O_Q(1))$; it is smooth and projective of dimension $g+r-2=d-g$, and $Q=F$ if $g=0$. Define $\kappa\colon Q\to|\Lc_0|$ by $(u,[\phi:\nu])\mapsto[\phi+\nu\cdot(u_1^{m'},\dots,u_r^{m'})]$, where $\phi\in H^0(\omega_Y)$ and $\nu\in\mathcal O(-m')_u=\C\,u^{\otimes m'}$ is read as a multiple of $(u_i^{m'})_i\in R$. It is well defined and $\Tf_F$-invariant. Then $\kappa^{-1}(\PP(H^0(\omega_Y)))=\{\nu=0\}=F\times\PP^{g-1}$, and $Q^\circ=\{\nu\ne0\}$ is the total space of $\mathcal O_F(m')^{\oplus g}$, which $\kappa$ maps to $\mathcal V$ linearly on the fibres over $F\to\PP(R)$. The restriction $Q^{\circ\circ}$ of $Q^\circ$ to $F^\circ$ is a $\Tf_F$-torsor over $U_0$, connected because $r\ge3$. By Steps~2 and~4 the $\mu_m$-torsor $\pi_Z^{-1}(U_0)\to U_0$ is the pushout of $Q^{\circ\circ}$ along $\varsigma$, both having the meridian images $\sigma^{a_i}$, so there is a $\varsigma$-equivariant lift $\hat q^\circ\colon Q^{\circ\circ}\to\pi_Z^{-1}(U_0)$ over $U_0$. The closure of its graph in $Q\times_{\Sym^dY}Z$ is finite and birational over the normal variety $Q$, hence isomorphic to $Q$ by Zariski's main theorem, and we obtain $\hat q\colon Q\to Z$ with $\pi_Z\circ\hat q=\kappa$.

\emph{Step 6 (injectivity).} We claim that $\hat q^*$ is injective on $H^d(Z,\C)_\psi$, with image $\xi^g\cup\varpi^*H^{r-2}(F,\C)_\alpha$, and likewise on $H^d(Z,\C)_{\bar\psi}$, with image $\xi^g\cup\varpi^*H^{r-2}(F,\C)_{-\alpha}$. On the summand $H^*(\Sym^dY,j_!\Lc_\psi)$ of $H^*(Z)=H^*(\Sym^dY,\pi_{Z*}\C)$, the map $\hat q^*$ is induced by the adjunction $j_!\Lc_\psi\to R\kappa_*\C_Q$, so it is the composite
\begin{equation}\label{eq:chain}
H^*(\Sym^dY,j_!\Lc_\psi)\xrightarrow{\ \sim\ }H^*_c(U_0,\Lc_\psi)\longrightarrow H^*_c(Q^{\circ\circ},\C)\longrightarrow H^*(Q,\C)\ .
\end{equation}
The first map is the isomorphism \eqref{eq:support}. The second is induced by $\Lc_\psi\to\kappa^\circ_*\C$, where $\kappa^\circ\colon Q^{\circ\circ}\to U_0$ is finite \'etale; $\kappa^\circ_*\C$ is semisimple, and $\Lc_\psi$ maps isomorphically onto its $\alpha$-isotypic summand for $\Tf_F$, because $\hat q^\circ$ is $\varsigma$-equivariant, so the second map is injective with image in the $\alpha$-part. The third is extension by zero. On $\alpha$-parts it is injective in degree $d$. First, every point of $Q^\circ\setminus Q^{\circ\circ}$ has a stabilizer in $\Tf_F$ on which $\alpha$ is non-trivial, so $H^*_c(Q^{\circ\circ})_\alpha\cong H^*_c(Q^\circ)_\alpha$. Second, $Q\setminus Q^\circ=F\times\PP^{g-1}$, with $\Tf_F$ acting trivially on the second factor, and $H^{d-1}(F\times\PP^{g-1})_\alpha=\bigoplus_kH^{d-1-2k}(F)_\alpha=0$, because $H^l(F)_\alpha=0$ for $l\ne r-2$ and $d-1-2k=r-2$ would force $2(g-k)=1$. By the long exact sequence of the pair, extension by zero is injective on $H^d_c(Q^\circ)_\alpha$, which is the Thom class of $Q^\circ\to F$ cupped with $\varpi^*H^{r-2}(F)_\alpha$. The extension by zero of the Thom class is the class of the section $Q_\infty=\PP_F(\mathcal O_F(-m'))\subset Q$, which is the transversal zero locus of the section of $\mathcal O_Q(1)^{\oplus g}$ induced by the projection to $\mathcal O_F^{\oplus g}$, hence of class $\xi^g$. This proves the claim.

\emph{Step 7 (a correspondence).} Let $\tilde Q$ be a resolution of an irreducible component of $Q\times_ZX^d$ that dominates $Q$, with $p_1\colon\tilde Q\to Q$ generically finite and surjective, $p_2\colon\tilde Q\to X^d$, and $\hat q\circ p_1=q\circ p_2$. Put $\Gamma_*=p_{2*}p_1^*\colon H^k(Q)\to H^{k+2g}(X^d)$ and
\[
\varepsilon_\psi=\frac1{|\Tc|}\sum_{(c,s)\in\Tc}\psi\Big(\prod_jc_j\Big)^{-1}(c,s)^*\in\C[\Tc]\ ;
\]
in degree $d$ it projects onto $\mathfrak l_\psi$, and its adjoint for the cup product is $\varepsilon_{\bar\psi}$. For $0\ne\beta_+\in H^{r-2}(F,\C)_\alpha$ and $0\ne\beta_Z\in H^d(Z,\C)_{\bar\psi}$, Step~6 gives $\hat q^*\beta_Z=\xi^g\cup\varpi^*\beta_-$ with $0\ne\beta_-\in H^{r-2}(F,\C)_{-\alpha}$, and
\begin{equation}\label{eq:pairing}
\int_{X^d}\varepsilon_\psi\Gamma_*\varpi^*\beta_+\cup q^*\beta_Z=\int_{\tilde Q}p_1^*\varpi^*\beta_+\cup p_1^*\hat q^*\beta_Z=\deg(p_1)\int_F\beta_+\cup\beta_-\ne0\ ,
\end{equation}
since $\xi^g$ is the class of a section of $\varpi$ and the lines $H^{r-2}(F)_{\pm\alpha}$ are dual under the cup product. Hence $\varepsilon_\psi\Gamma_*\varpi^*\beta_+$ spans $\mathfrak l_\psi$. If $\beta_+\in\Alg(F)_\Q\otimes\C$, this class lies in $\Alg(X^d)_\Q\otimes\C$, because $\varepsilon_\psi$ is a combination of graphs of automorphisms and cycle class maps commute with pullbacks between smooth varieties and with proper pushforwards \cite{Fu98}; see e.g.\ \cite{HWXZ21}.

\emph{Step 8 (transfer to the Jacobian).} Fix $P_0\in X$ and let $f\colon X^d\to J(X)$, $(P_1,\dots,P_d)\mapsto\sum_j(P_j-P_0)$. Then $f^*$ maps $\Lambda_\psi$ isomorphically onto $\mathfrak l_\psi$: for $\eta_1,\dots,\eta_d\in W_\psi$, $f^*(\eta_1\wedge\dots\wedge\eta_d)=\prod_k\sum_j\pr_j^*\eta_k$, and the terms with two $\eta_k$ in the same factor vanish because $\eta_k\cup\eta_l\in H^2(X)_{\psi^2}=0$, as $\psi^2\ne1$ for $m\ge3$. The spaces $H^1(X,\C)_{\psi^t}$, $t\in(\Z/m)^\times$, are distinct of dimension $d$, and there are at least two of them, so $2d\le2g(X)$. Hence $f$ factors through $\Sym^dX$, which maps birationally onto its image in $J(X)$, and by the projection formula and Poincar\'e's formula (see e.g.\ \cite{PZ27})
\begin{equation}\label{eq:poincare}
f_*f^*x=x\cup f_*1=d!\,x\cup\frac{\theta^{g(X)-d}}{(g(X)-d)!}\ ,\qquad x\in H^d(J(X))\ ,
\end{equation}
where $\theta$ is the class of a theta divisor. Cup product with $\theta^{g(X)-d}$ is an isomorphism $H^d(J(X))\to H^{2g(X)-d}(J(X))$ whose inverse is induced by an algebraic correspondence, because the Lefschetz standard conjecture holds for abelian varieties \cite{Li68,Kl68}. So if $\alpha'\in\mathfrak C_{m'}^{r-2}$, Steps 6--8 applied to an algebraic $\beta_+$ spanning $H^{r-2}(F,\C)_\alpha$ give $\Lambda_\psi\subset\Alg(J(X))_\Q\otimes\C$. This proves (a).

\emph{Step 9 (fully paired data).} If $(a_i)$ is fully paired, then $r$ is even and $(a'_i)$ is fully paired, because dividing by $e$ keeps the pairs. By Lemma~\ref{lem:fullypaired}, $\alpha'$ lies in $\mathfrak C_{m'}^{r-2}$, so (a) applies. Multiplication by $t\in(\Z/m)^\times$ preserves full pairing, so (a) applies to every $\psi^t$, with the generator of $\mu_m$ on which $\psi^t$ takes the value $\zeta_m$. Each pair contributes $1$ to $\sum_i\langle ta_i/m\rangle$ and to $\sum_i\langle-ta_i/m\rangle$, so both Hodge numbers of $H^1(X,\C)_{\psi^t}$ are $g-1+r/2=d/2$. Finally the subspace in (b) is rational, being stable under the Galois group, and its complexification $\bigoplus_t\bigwedge^dH^1(X,\C)_{\psi^t}$ lies in $\Alg(J(X))_\Q\otimes\C$; so it consists of algebraic classes.
\end{proof}

\begin{remark}[Schoen's theorem]\label{rem:schoen}
For fully paired data, which Schoen calls simple, his Theorem~2.0 and Corollary~3.1 \cite{Sc88} state that the Weil Hodge structure of the generalized Prym variety of $X\to Y$, whose complexification is the space in Theorem~\ref{thm:fermatcone}(b), is spanned by algebraic classes, for every $m>2$ and every genus of $Y$; his transfer to the Prym variety uses Poincar\'e's formula and Lieberman's algebraic inverse of the Lefschetz operator, as in Step~8. His proof of the key Lemma~2.8 \cite{Sc88} chooses, for each pair $(a_{2i-1},a_{2i})$, a prime $p\mid m$ with $p\nmid a_{2i-1}$. Such a prime does not exist when $a_{2i-1}$ is divisible by every prime factor of $m$, as for $m=12$ and the pair $(6,6)$, which occurs in the subcovers $j=4,10$ of Table~\ref{tab:subcovers}. Moreover, the last display of that proof identifies the invariants of the subgroup of index $p$ with those of $\mu_m$, which excludes the characters of order $p$ but not the faithful characters unless $m=p$. As printed, the argument is complete for $m$ prime, whereas the ramified subcovers of Table~\ref{tab:subcovers} have $m\in\{6,12\}$. In the proof of Lemma~4.4 of \cite{Sc89}, the analogue of Lemma~2.8 in that paper, Schoen sketches in two sentences a different argument for this step, with a prime $p\mid m$ such that the quotient by the subgroup of order $p$ is ramified over $b_{2i-1}$, which always exists, and remarks that Lemma~2.8 should have been proved that way; since a faithful character is non-trivial on every non-trivial subgroup, this argument removes both difficulties. The sketch invokes the argument of \cite[Sublemma~2.9]{Sc88}, which uses that $E_i$ and a quotient of $F_i$, minus a divisor, are $\PP^1$-bundles with a section over the blown-up locus, where $E_i$ is the exceptional divisor of the $i$-th blow-up and $F_i$ its preimage in the cover; when $\gcd(m,a_{2i-1})>1$ the fibre of $F_i$ over a general point of the blown-up locus consists of $\gcd(m,a_{2i-1})$ disjoint copies of $\PP^1$, so the argument does not apply verbatim. This is the case for every pair in Table~\ref{tab:subcovers}, whose exponents are all non-units modulo $m$, and Theorem~\ref{thm:fermatcone} gives a complete proof by another route. The current version of \cite{Sev26a} replaces this step by the statement that the $\chi$-part of $H^*(F_i,\C)$ vanishes for every faithful character $\chi$ of $\mu_m$, which it derives by writing this part as the cohomology of $E_i$ with coefficients in the extension by zero of a rank-one local system with non-trivial monodromy around the strict transforms of the branch divisors, and by applying proper base change to the projection of the $\PP^1$-bundle $E_i$ to the blown-up locus, on each fibre of which this cohomology vanishes. Schoen's 1989 paper uses the correspondence with Fermat varieties for branching data in which the exponents outside some inverse pairs generate $\Z/m$ \cite{Sc89}; Step~6 is a self-contained proof of injectivity.
\end{remark}

\begin{remark}[a related preprint]\label{rem:openai}
Lemma~3.4 of the preprint \cite{OA26a} claims, for every connected cyclic cover of curves and every faithful character, that the top exterior power of the eigenspace lies in the span of the images of the cohomology of CM abelian varieties under algebraic correspondences \cite{OA26a}. Its proof uses the construction of Steps~1--5, for which \cite{OA26a} names Schoen's work \cite{Sc88} as a direct precedent, and its injectivity step uses Deligne's weight argument \cite{OA26a}, whereas Step~6 uses extension by zero.
\end{remark}

\section{Weil classes on every member of \texorpdfstring{$\Hc$}{H}}\label{sec:member}

In this section $C$ is a member of $\Hc$. The data used below (local monodromies, numbers of branch points, genera of quotients) are topological and constant on $\Hc$, and no genericity is used.

\subsection{Cyclic subcovers and the relation}\label{sec:subcovers}
The centre $Z(G)$ is cyclic of order $6$; let $\chi_\rho$ be the central character of $\rho$. Exactly fourteen irreducible representations of $G$ have central character $\chi_\rho$ (Appendix~\ref{app:comp}). We label them $\rho_1=\rho,\rho_2,\dots,\rho_{14}$ as in Table~\ref{tab:characters}, where they are distinguished by their degree, by $\dim M_{\rho_k}$, computed by \eqref{eq:CW} from the character values on the classes of the $\gamma_i$, and by the character value $\chi_{\rho_k}(\gamma_1)$ at the reflection $\gamma_1$ of order $3$ and determinant $\zeta^4$.

For a subgroup $H\le G$ containing $Z(G)$ and a character $\psi\colon H\to\C^\times$ with $\psi|_{Z(G)}=\chi_\rho$, put
\begin{equation}\label{eq:WHpsi}
W_{H,\psi}=H^1(C,\C)^{(H,\psi)}=\bigoplus_{k=1}^{14}\rho_k^{(H,\psi)}\otimes M_{\rho_k}\ ,\qquad v_{H,\psi}(\rho_k)=\dim\rho_k^{(H,\psi)}=\langle\rho_k|_H,\psi\rangle_H\ ;
\end{equation}
only the $\rho_k$ contribute, since $Z(G)$ acts on $\rho'^{(H,\psi)}$ through $\psi|_{Z(G)}=\chi_\rho$, and the last equality is Frobenius reciprocity. Let $X=C/\ker\psi$ and $Y=C/H$. Then $X\to Y$ is a connected Galois cover with cyclic group $H/\ker\psi\cong\mu_m$, $m$ the order of $\psi$, branched exactly at the $r_\psi$ points of $Y$ at which $\psi$ of the local monodromy is non-trivial. By transfer, pullback identifies the eigenspace of $H^1(X,\C)$ on which $H/\ker\psi$ acts through $\psi$ with $W_{H,\psi}$, so $\dim W_{H,\psi}=2g(Y)-2+r_\psi$ (Section~\ref{sec:covers}). This eigenspace is $W_{\psi'}$ in the notation of Section~\ref{sec:fermatcone}, for the character $\psi'$ of $H/\ker\psi$ induced by $\psi^{-1}$ and the generator on which $\psi'$ takes the value $\zeta_m$.

By Brauer's induction theorem (see e.g.\ \cite{BN25}) one may look for integral relations between $e_\rho$ and the vectors $v_{H,\psi}$. We use the following one, found by lattice reduction and checked exactly.

\begin{proposition}[computer-assisted]\label{prop:relation}
There are eleven pairs $(H_j,\psi_j)$ as above, with the data of Table~\ref{tab:subcovers}, such that for the signs $c_j$ of Table~\ref{tab:subcovers} and $v_j=v_{H_j,\psi_j}$, given in Table~\ref{tab:characters},
\begin{equation}\label{eq:relation}
e_\rho=\sum_{j=1}^{11}c_j\,v_j\ .
\end{equation}
For every $j$, the cover $X_j=C/\ker\psi_j\to Y_j=C/H_j$ is cyclic of degree $m_j$ and branched at $r_j$ points with the local exponents of Table~\ref{tab:subcovers}, which are fully paired, and
\begin{equation}\label{eq:dimW}
d_j:=\dim W_j=2g(Y_j)-2+r_j=\sum_{k=1}^{14}v_j(\rho_k)\dim M_{\rho_k}\ ,\qquad W_j=W_{H_j,\psi_j}\ .
\end{equation}
\end{proposition}

The proof is the computation of Appendix~\ref{app:comp}. Taking the scalar product of \eqref{eq:relation} with the vector $(\dim M_{\rho_k})_k$ gives the check $\sum_jc_jd_j=28374-28368=6=\dim M_\rho$ on the column $d$ of Table~\ref{tab:subcovers}.

\begin{table}[ht]
\centering\small
\caption{The eleven cyclic subcovers $X_j\to Y_j$ of \eqref{eq:relation}. Here $|H_j|$ is the order of the subgroup, $m$ the order of $\psi_j$, $r$ the number of branch points, $d=\dim W_j$, $m'$ the degree of the Fermat variety in Theorem~\ref{thm:fermatcone}, and the exponents are listed as value\,:\,multiplicity in $\Z/m$. The last column names the result that makes $\Lambda_j$ algebraic (Section~\ref{sec:lines}).}\label{tab:subcovers}
\begin{tabular}{rrrrrrrrrlc}
\toprule
$j$ & $c_j$ & $|H_j|$ & $m$ & $r$ & $g(Y_j)$ & $d$ & $g(X_j)$ & $m'$ & exponents & input\\
\midrule
1 & $-1$ & 432 & 6 & 544 & 989 & 2520 & 7015 & 6 & 2:270, 3:4, 4:270 & Thm.~\ref{thm:fermatcone}\\
2 & $+1$ & 486 & 6 & 384 & 913 & 2208 & 6241 & 3 & 2:192, 4:192 & Thm.~\ref{thm:fermatcone}\\
3 & $-1$ & 324 & 6 & 448 & 1361 & 3168 & 9049 & 6 & 2:216, 3:16, 4:216 & Thm.~\ref{thm:fermatcone}\\
4 & $+1$ & 288 & 12 & 654 & 1537 & 3726 & 21043 & 6 & 4:324, 6:6, 8:324 & Thm.~\ref{thm:fermatcone}\\
5 & $+1$ & 216 & 24 & 0 & 2341 & 4680 & 56161 & -- & \'etale & \cite{Sc88}\\
6 & $+1$ & 144 & 6 & 336 & 3397 & 7128 & 21043 & 6 & 2:162, 3:12, 4:162 & Thm.~\ref{thm:fermatcone}\\
7 & $-1$ & 120 & 24 & 0 & 4213 & 8424 & 101089 & -- & \'etale & \cite{Sc88}\\
8 & $+1$ & 108 & 12 & 0 & 4681 & 9360 & 56161 & -- & \'etale & \cite{Sc88}\\
9 & $+1$ & 3888 & 6 & 160 & 77 & 312 & 775 & 6 & 2:78, 3:4, 4:78 & Thm.~\ref{thm:fermatcone}\\
10 & $-1$ & 72 & 12 & 672 & 6793 & 14256 & 84169 & 6 & 4:324, 6:24, 8:324 & Thm.~\ref{thm:fermatcone}\\
11 & $+1$ & 972 & 6 & 64 & 449 & 960 & 2809 & 6 & 2:24, 3:16, 4:24 & Thm.~\ref{thm:fermatcone}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering\small
\caption{The fourteen irreducible representations $\rho_k$ of $G$ with central character $\chi_\rho$, their degree, $\dim M_{\rho_k}$, the character value at the reflection $\gamma_1$ of order $3$ and determinant $\zeta^4$, and the multiplicity vectors $v_j$ of Table~\ref{tab:subcovers}, as columns: the entry in row $k$ and column $v_j$ is $v_j(\rho_k)$. With the signs $c_j$, the signed sum of the entries of row $k$ is $1$ for $k=1$ and $0$ otherwise, which is \eqref{eq:relation}, and $d_j=\sum_kv_j(\rho_k)\dim M_{\rho_k}$.}\label{tab:characters}
\begin{tabular}{rrrc@{\qquad}rrrrrrrrrrr}
\toprule
$k$ & $\dim\rho_k$ & $\dim M_{\rho_k}$ & $\chi_{\rho_k}(\gamma_1)$ & $v_1$ & $v_2$ & $v_3$ & $v_4$ & $v_5$ & $v_6$ & $v_7$ & $v_8$ & $v_9$ & $v_{10}$ & $v_{11}$\\
\cmidrule(r){1-4}\cmidrule(l){5-15}
 & & & $c_j$ & $-1$ & $+1$ & $-1$ & $+1$ & $+1$ & $+1$ & $-1$ & $+1$ & $+1$ & $-1$ & $+1$\\
\midrule
1 & 4 & 6 & $2-\zeta^2$ & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1\\
2 & 4 & 42 & $-1+2\zeta^2$ & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0\\
3 & 20 & 102 & $7+7\zeta^2$ & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 0 & 2 & 0\\
4 & 20 & 102 & $1-5\zeta^2$ & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 0 & 1 & 0\\
5 & 20 & 138 & $-5-8\zeta^2$ & 2 & 0 & 0 & 2 & 1 & 0 & 1 & 1 & 0 & 1 & 0\\
6 & 20 & 174 & $-5+\zeta^2$ & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 1 & 0 & 2 & 0\\
7 & 20 & 174 & $-8-5\zeta^2$ & 2 & 0 & 1 & 2 & 1 & 1 & 1 & 1 & 0 & 1 & 0\\
8 & 36 & 162 & $9$ & 0 & 0 & 1 & 0 & 1 & 1 & 2 & 2 & 0 & 2 & 1\\
9 & 36 & 270 & $9\zeta^2$ & 0 & 1 & 0 & 0 & 1 & 2 & 2 & 2 & 1 & 5 & 0\\
10 & 60 & 342 & $3-6\zeta^2$ & 1 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 0 & 4 & 1\\
11 & 60 & 378 & $3+3\zeta^2$ & 0 & 1 & 1 & 1 & 1 & 3 & 3 & 3 & 0 & 5 & 0\\
12 & 60 & 450 & $-6+3\zeta^2$ & 1 & 1 & 1 & 1 & 2 & 3 & 3 & 3 & 0 & 6 & 1\\
13 & 64 & 384 & $8+8\zeta^2$ & 0 & 1 & 1 & 0 & 2 & 3 & 3 & 4 & 0 & 6 & 0\\
14 & 80 & 552 & $-8-8\zeta^2$ & 2 & 1 & 2 & 3 & 2 & 3 & 4 & 5 & 0 & 6 & 0\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The determinant lines of the subcovers}\label{sec:lines}
For each $j$ let $\Lambda_j=\bigwedge^{d_j}W_j\subset H^{d_j}(J(C),\C)$.

\begin{proposition}\label{prop:lines}
For every $j$, $\Lambda_j\subset\Alg(J(C))_\Q\otimes\C$.
\end{proposition}

\begin{proof}
For the eight ramified subcovers, $j\in\{1,2,3,4,6,9,10,11\}$, the cover $X_j\to Y_j$ is connected and cyclic of degree $m_j\in\{6,12\}$, with $r_j\ge64$ branch points and fully paired exponents (Proposition~\ref{prop:relation}), so Theorem~\ref{thm:fermatcone}(b) shows that the top exterior power of the eigenspace of $H^1(X_j,\C)$ corresponding to $W_j$ lies in $\Alg(J(X_j))_\Q\otimes\C$.

For the three \'etale subcovers, $j\in\{5,7,8\}$, we have $r_j=0$, $m_j\in\{24,24,12\}$ and $g(Y_j)\in\{2341,4213,4681\}$. Schoen's theorem \cite[Theorem~2.0, Corollary~3.1]{Sc88} applies with $r=0$, for which his simplicity condition is empty \cite{Sc88}, and shows that the rational subspace whose complexification is the sum of the top exterior powers of the faithful eigenspaces of $H^1(X_j)$ consists of algebraic classes; each of these top exterior powers, in particular the one corresponding to $W_j$, lies in the complexification of that subspace, hence in $\Alg(J(X_j))_\Q\otimes\C$. Patel and Zhang prove the same for \'etale covers with finite abelian group over a curve of genus at least $2$ \cite{PZ27}, which gives a second reference for these three subcovers.

The cover $C\to X_j$ induces the norm map $J(C)\to J(X_j)$, whose pullback on $H^1$ is the pullback $H^1(X_j)\to H^1(C)^{\ker\psi_j}$, an isomorphism that maps the eigenspace in question onto $W_j$. Pullback preserves $\Alg_\Q\otimes\C$, so $\Lambda_j\subset\Alg(J(C))_\Q\otimes\C$.
\end{proof}

\subsection{A correspondence in \texorpdfstring{$\C[G]$}{C[G]} and a contraction}\label{sec:assembly}
We realize \eqref{eq:relation} by a matrix over $\C[G]$ acting on products of copies of $J(C)$, and isolate the line of $\rho$ by a contraction. Take one copy of $J(C)$ for each $j$: let $J_+=J(C)^7$, with one factor for each $j$ with $c_j=+1$, let $J_-=J(C)^4$, with one factor for each $j$ with $c_j=-1$, and let $J_0$ be one further copy of $J(C)$. Let $U_+=\bigoplus_{c_j=+1}W_j\subset H^1(J_+,\C)$, each $W_j$ in its own factor, and write $U_+=\bigoplus_k\mathfrak u_+(\rho_k)\otimes M_{\rho_k}$ with $\mathfrak u_+(\rho_k)=\bigoplus_{c_j=+1}\rho_k^{(H_j,\psi_j)}\subset\rho_k^{\oplus7}$. Fix $w'\in\rho$, $w'\ne0$, and let
\[
U_{w'}=(w'\otimes M_\rho)\oplus U_-\subset H^1(J_0\times J_-,\C)\ ,\qquad U_-=\bigoplus_{c_j=-1}W_j\ ,
\]
with $w'\otimes M_\rho$ in the factor $J_0$. Then $U_{w'}=\bigoplus_k\mathfrak u_{w'}(\rho_k)\otimes M_{\rho_k}$ with $\dim\mathfrak u_{w'}(\rho_k)=\delta_{k1}+\sum_{c_j=-1}v_j(\rho_k)=\sum_{c_j=+1}v_j(\rho_k)=\dim\mathfrak u_+(\rho_k)$ by \eqref{eq:relation}. In particular $n_+:=\dim U_+=\dim U_{w'}=28374$, and $n_-:=\dim U_-=28368$.

\begin{proposition}\label{prop:assembly}
For every non-zero $w'\in\rho$, the line $\Lambda_{w'}=\bigwedge^6(w'\otimes M_\rho)\subset H^6(J(C),\C)$ lies in $\Alg(J(C))_\Q\otimes\C$.
\end{proposition}

\begin{proof}
For each $k$ choose a linear map $A_k\colon\rho_k^{\oplus7}\to\rho_k^{\oplus5}$ that maps $\mathfrak u_+(\rho_k)$ isomorphically onto $\mathfrak u_{w'}(\rho_k)$, and $A_{\rho'}=0$ for the other irreducible $\rho'$. Since $\C[G]=\bigoplus_{\rho'}\End(\rho')$, the collection $\Psi=(A_{\rho'})_{\rho'}$ is an element of $\mathrm{Mat}_{5\times7}(\C[G])$. For $\Psi_0=(x_{ab})\in\mathrm{Mat}_{5\times7}(\Z[G])$, with $x_{ab}=\sum_gn_{ab,g}\,g$, let $f_{\Psi_0}\colon J_0\times J_-\to J_+$ be the homomorphism whose $b$-th component is $\sum_a\sum_gn_{ab,g}\,g^{-1}\circ\pr_a$, with $G$ acting on $J(C)$ through its action on $C$. Its pullback $H^1(J(C))^{\oplus7}\to H^1(J(C))^{\oplus5}$ is $(y_b)_b\mapsto(\sum_bx_{ab}\cdot y_b)_a$, with $G$ acting on $H^1$ as in the Conventions. Extending $\Psi_0\mapsto f_{\Psi_0}^*$ linearly, $\Psi$ acts by a map $\Psi^*\colon H^1(J_+,\C)\to H^1(J_0\times J_-,\C)$, through $A_{\rho'}$ on the factors $\rho'$, and $\Psi^*$ maps $U_+$ isomorphically onto $U_{w'}$.

The map $\Phi\colon\Psi\mapsto\bigwedge^{n_+}\Psi^*\in\Hom(H^{n_+}(J_+,\C),H^{n_+}(J_0\times J_-,\C))$ is a homogeneous polynomial map with rational coefficients in the coordinates of $\mathrm{Mat}_{5\times7}(\C[G])$. For $\Psi_0\in\mathrm{Mat}_{5\times7}(\Q[G])$ and an integer $N\ne0$ with $N\Psi_0$ integral, $\Phi(\Psi_0)=N^{-n_+}f_{N\Psi_0}^*$ maps algebraic classes to algebraic classes. Since $\mathrm{Mat}_{5\times7}(\Q[G])$ is Zariski dense in $\mathrm{Mat}_{5\times7}(\C[G])$, every linear form that vanishes on $\Phi(\mathrm{Mat}_{5\times7}(\Q[G]))$ vanishes at $\Phi(\Psi)$, so $\Phi(\Psi)$ lies in the complex span of maps that preserve $\Alg_\Q$, and it maps $\Alg(J_+)_\Q\otimes\C$ into $\Alg(J_0\times J_-)_\Q\otimes\C$. The class $\Lambda_+=\bigwedge^{n_+}U_+$ is, up to sign, the product of the pullbacks of the $\Lambda_j$, $c_j=+1$, from the factors of $J_+$, so it lies in $\Alg(J_+)_\Q\otimes\C$ by Proposition~\ref{prop:lines}. Hence
\begin{equation}\label{eq:keyidentity}
\Phi(\Psi)\Lambda_+=\det\big(\Psi^*|_{U_+}\big)\cdot\Lambda_{w'}\otimes\Lambda_-\in\Alg(J_0\times J_-)_\Q\otimes\C\ ,\qquad\Lambda_-=\bigwedge\nolimits^{n_-}U_-\ ,
\end{equation}
with $\det(\Psi^*|_{U_+})\ne0$ computed in bases of $U_+$ and $U_{w'}$, and $\Lambda_{w'}\otimes\Lambda_-=\pr_{J_0}^*\Lambda_{w'}\cup\pr_{J_-}^*\Lambda_-$.

Let $\theta$ be the class of a $G$-invariant product polarization on $J_-$, $E$ its Riemann form on $H^1(J_-)$, and $g_-=\dim J_-$. Since $E$ is $G$-invariant, it pairs the part of $H^1(J_-,\C)$ with central character $\chi_\rho$ only with the part with central character $\bar\chi_\rho$; as $\chi_\rho$ is not real, $U_-$ is isotropic and $U_-\cap\bar U_-=0$. The space $U_-$ is a sum of complex sub-Hodge structures, so $U_-=U_-^{1,0}\oplus U_-^{0,1}$, and the Hermitian form $iE(x,\bar y)$ is definite on $H^{1,0}$ and on $H^{0,1}$, with opposite signs, which are orthogonal for it. If $x=x'+x''\in U_-$ satisfies $E(x,\bar y)=0$ for all $y\in U_-$, then taking $y=x'$ and $y=x''$ gives $x'=x''=0$. So $E$ pairs $U_-$ perfectly with $\bar U_-$, $\widetilde U_-=U_-\oplus\bar U_-$ is a non-degenerate real sub-Hodge structure, and $H^1(J_-,\C)=\widetilde U_-\oplus\widetilde U_-^\perp$. Accordingly $\theta=\theta_1+\theta_2$, with $\theta_1$ and $\theta_2$ the classes of the restrictions of $E$, and
\[
\Lambda_-\cup\bar\Lambda_-\cup\theta^{g_--n_-}=\Lambda_-\cup\bar\Lambda_-\cup\theta_2^{g_--n_-}\ne0\ ,
\]
a product of top-degree forms on $\widetilde U_-$ and on $\widetilde U_-^\perp$. The class $\Theta_-=\bar\Lambda_-\cup\theta^{g_--n_-}$ lies in $\Alg(J_-)_\Q\otimes\C$, because $\Lambda_-$ does by Proposition~\ref{prop:lines}, $\Alg_\Q\otimes\C$ is stable under complex conjugation, and $\theta$ is algebraic. Hence
\[
\pr_{J_0*}\big((\Lambda_{w'}\otimes\Lambda_-)\cup\pr_{J_-}^*\Theta_-\big)=\pm\Big(\int_{J_-}\Lambda_-\cup\Theta_-\Big)\,\Lambda_{w'}
\]
lies in $\Alg(J(C))_\Q\otimes\C$, with a non-zero coefficient.
\end{proof}

\subsection{Rational Weil classes}\label{sec:rational}
It remains to pass from the lines $\Lambda_{w'}$ to the rational Weil classes.

\begin{theorem}\label{thm:member}
For every $C$ in $\Hc$, every class in $\HW(A_C)$ is algebraic.
\end{theorem}

\begin{proof}
Let $w\in V_\rho\setminus\{0\}$ be rational and write $w=w'+w''$ in $V_\rho\otimes\C=\rho\oplus\bar\rho$, so that $w''=\bar w'$ and $w'\ne0$. By Lemma~\ref{lem:BC}(ii), evaluation at $w$ embeds $B_C$ into $H^1(C,\Q)$ as a sub-Hodge structure, which is $p^*H^1(B_w,\Q)$ for a quotient $p\colon J(C)\to B_w$; we give $B_w$ the transported action of $K$, so that $B_w$ is $K$-isogenous to $A_C$. The two eigenspaces of $K$ on $H^1(B_w,\C)$ pull back to $w'\otimes M_\rho$ and $w''\otimes M_{\bar\rho}$, so
\[
p^*\HW(B_w)\otimes\C=\C\,\Lambda_{w'}\oplus\C\,\bar\Lambda_{w'}\subset\Alg(J(C))_\Q\otimes\C
\]
by Proposition~\ref{prop:assembly}, and $p^*\HW(B_w)\subset(\Alg(J(C))_\Q\otimes\C)\cap H^6(J(C),\Q)=\Alg(J(C))_\Q$. With $p'\colon B_w\to J(C)$ such that $p\circ p'$ is multiplication by an integer $N\ne0$ (Poincar\'e reducibility), $\HW(B_w)=N^{-6}p'^*p^*\HW(B_w)$ consists of algebraic classes, and by Lemma~\ref{lem:isogeny} so does $\HW(A_C)$.
\end{proof}

\section{Dominance}\label{sec:dominance}

Locally on $\Hc$, a flat $K$-isometry of $(B_C,h_w)$ with a fixed Hermitian space $(V,h)$ defines the period map $C\mapsto$ (Hodge structure of $B_C$) $\in\Df$; its rank at a point does not depend on the choices.

\begin{theorem}\label{thm:dominance}
The period map of $\Hc$ has rank $9$ at a general point.
\end{theorem}

The rank is at most $\dim\Df=9$. We bound it from below by the rank of a limit of the codifferential at a boundary point, using the standard facts \ref{T:griffiths}--\ref{T:semicont}.

\subsection{The boundary point and a plumbing family}\label{sec:plumbing}
Let the branch points be real and ordered, and let them collide in the five clusters $\{1,2\}$, $\{3,4\}$, $\{6,7\}$, $\{8,9\}$, $\{11,12\}$. The stable model of the base is a curve with a main component $P_0\cong\PP^1$, carrying eight special points (the five nodes and the branch points $x_5$, $x_{10}$, $x_{13}$), and five components $P_\nu\cong\PP^1$, one for each cluster $\nu$, each carrying two branch points and a node. The admissible $G$-cover $C_0$ over it \cite{HM82} has the local monodromies $\gamma_1\gamma_2,\gamma_3\gamma_4,\gamma_5,\gamma_6\gamma_7,\gamma_8\gamma_9,\gamma_{10},\gamma_{11}\gamma_{12},\gamma_{13}$ on $P_0$, which commute with each other (Appendix~\ref{app:comp}). For the four clusters $\{1,2\},\{6,7\},\{8,9\},\{11,12\}$ the two monodromies are inverse to each other, so the node has trivial monodromy; we call these nodes \emph{trivial}. For the cluster $\{3,4\}$ the monodromies $\gamma_3$, $\gamma_4$ do not commute and $\gamma_3\gamma_4$ has order $6$.

At each $G$-orbit of nodes of $C_0$ we plumb $G$-equivariantly, replacing a neighbourhood $zz'=0$ of a node by $zz'=t_\nu$ in coordinates on which its stabilizer acts by inverse characters, so that $zz'$ is invariant. For a trivial node $\nu$ with centre $c_\nu\in P_0$, the plumbing of the base is $x-c_\nu=t_\nu y$, with $y$ the coordinate on $P_\nu$ in which the node is at $\infty$, so the plumbed curve is the $G$-cover of $\PP^1$ branched at $x=c_\nu+t_\nu y$ for the two branch points $y$ of $P_\nu$. At the node of $\{3,4\}$, whose stabilizer has order $6$, the base is plumbed by $x-c_{(3,4)}=t_{(3,4)}^6y$. Together with the positions of the eight special points of $P_0$, this gives a flat proper family $\mathcal C\to\Delta^5\times\mathcal U$, with $\mathcal U\subset\C^8$ a neighbourhood of the initial positions, whose fibres are nodal and are smooth exactly where all $t_\nu\ne0$. Its smooth fibres near real positions with small $t_\nu>0$ are covers branched at real ordered points with the tuple $\gamma$, so they lie in $\Hc$, and so do all its smooth fibres. By \ref{T:semicont}, the rank of the period map of $\mathcal C$ at a point is at most the rank of the period map of $\Hc$ at a general point, so one point of rank $9$ suffices.

\subsection{Two lemmas}\label{sec:lemmas}
Fix a $G$-invariant Hermitian inner product on $\rho$, an orthonormal basis $\varepsilon_1,\dots,\varepsilon_4$, and identify $\bar\rho$ with $\rho^\vee$, with dual basis $\varepsilon^1,\dots,\varepsilon^4$. For a smooth or nodal fibre $C$ write $F^1_\rho=\Hom_G(\rho,H^0(\omega_C))$ and $F^1_{\bar\rho}=\Hom_G(\rho^\vee,H^0(\omega_C))$, and for $\phi\in F^1_\rho$, $\eta\in F^1_{\bar\rho}$ put
\begin{equation}\label{eq:phieta}
\phi\eta=\sum_{i=1}^4\phi(\varepsilon_i)\,\eta(\varepsilon^i)\in H^0(\omega_C^{\otimes2})\ ,
\end{equation}
which does not depend on the basis and is $G$-invariant, because $\sum_i\varepsilon_i\otimes\varepsilon^i$ is the invariant identity tensor of $\rho\otimes\rho^\vee$. For $f\in M_\rho$ and $f'\in M_{\bar\rho}=\Hom_G(\rho^\vee,H^1(C,\C))$ put $E_\rho(f,f')=\sum_iE_C(f(\varepsilon_i),f'(\varepsilon^i))$. Since $E_C$ is $G$-invariant and perfect, it pairs the $\rho$-isotypic part of $H^1(C,\C)$ perfectly with the $\rho^\vee$-isotypic part, so $E_\rho$ is a perfect pairing between $M_\rho$ and $M_{\bar\rho}$. The point of $\Df$ attached to a smooth fibre $C$ is $F^1_\rho\subset M_\rho$, and the tangent space there is $\Hom(F^1_\rho,M_\rho/F^1_\rho)\cong(F^1_\rho\otimes F^1_{\bar\rho})^\vee$, by $E_\rho$.

\begin{lemma}[isotypic Griffiths formula]\label{lem:griffiths}
At a point with smooth fibre $C$, the codifferential of the period map sends $\phi\otimes\eta\in F^1_\rho\otimes F^1_{\bar\rho}$ to the linear form $\partial\mapsto\pm\langle\KS(\partial),\phi\eta\rangle$, with a sign that does not depend on $\partial$, $\phi$, $\eta$.
\end{lemma}

\begin{proof}
By \ref{T:griffiths} the derivative of the Hodge filtration of $H^1(C)$ along a tangent vector $\partial$ is cup product with $\KS(\partial)$. The family is $G$-equivariant, so $\KS(\partial)$ is $G$-invariant and cup product with it commutes with $G$; hence the derivative of the period map along $\partial$ is composition with $\KS(\partial)\cup$, from $F^1_\rho$ to $\Hom_G(\rho,H^1(C)/F^1)=M_\rho/F^1_\rho$. Since $F^1$ is isotropic for $E_C$ and of half dimension, $E_C$ pairs $H^1(C)/F^1$ perfectly with $F^1$, and $E_\rho$ identifies $M_\rho/F^1_\rho$ with the dual of $F^1_{\bar\rho}$. So the codifferential sends $\phi\otimes\eta$ to $\partial\mapsto E_\rho(\KS(\partial)\cup\phi,\eta)=\pm\sum_i\langle\KS(\partial),\phi(\varepsilon_i)\eta(\varepsilon^i)\rangle=\pm\langle\KS(\partial),\phi\eta\rangle$.
\end{proof}

On the collar of one lift of a node $\nu$ to $C$, write the $\rho^\vee$-valued form $\sum_i\phi(\varepsilon_i)\otimes\varepsilon^i$ as $\sum_nA_n\,z^n\,dz/z$ with $A_n\in\C^4$, and the $\rho$-valued form $\sum_i\eta(\varepsilon^i)\otimes\varepsilon_i$ as $\sum_nB_n\,z^n\,dz/z$; we write $A_n\cdot B_n$ for the contraction of \eqref{eq:phieta}. For holomorphic frames, the coefficients are integrals over a fixed circle of sections of $\pi_*\omega_{\mathcal C/\Delta}$, hence holomorphic on all of $\Delta^5\times\mathcal U$.

\begin{lemma}[Picard--Lefschetz constant]\label{lem:picardlefschetz}
Let $\nu$ be a trivial node and $N_\nu$ the logarithm of the monodromy of the local system $H^1$ of the smooth fibres of $\mathcal C$ around $t_\nu=0$. Since $N_\nu$ commutes with $G$, it acts on $M_\rho$ by composition; write $N_\nu|_{M_\rho}$ for this action. At every point with smooth fibre,
\begin{equation}\label{eq:PL}
A_0^\nu(\phi)\cdot B_0^\nu(\eta)=c_{\mathrm{PL}}\,E_\rho(N_\nu\phi,\eta)\ ,\qquad c_{\mathrm{PL}}=\frac{\pm1}{(2\pi i)^2\,|G|}\ ,
\end{equation}
with a sign that does not depend on $\nu$. Consequently, if $\sum_\nu k_\nu N_\nu|_{M_\rho}=0$ at one smooth fibre, then $\sum_\nu k_\nu A_0^\nu\cdot B_0^\nu\equiv0$ on $\Delta^5\times\mathcal U$.
\end{lemma}

\begin{proof}
Let $C$ be a smooth fibre. The node $\nu$ has trivial monodromy, so its collar in the base lifts to $|G|$ disjoint collars in $C$, permuted simply transitively by $G$; let $\delta$ be the core circle of one of them and $\delta_g=g(\delta)$. The loop $t_\nu\mapsto e^{i\vartheta}t_\nu$, $\vartheta\in[0,2\pi]$, moves the two clustered branch points once around each other, and by \ref{T:dehn} its monodromy on $C$ is the product of the Dehn twists about the vanishing circles $\delta_g$. These are disjoint, so the twists commute and the classes $[\delta_g]$ have zero intersection numbers; the monodromy is $1+N_\nu$ with $N_\nu^2=0$ and
\[
E_C(N_\nu u,u')=\pm\sum_{g\in G}\int_{\delta_g}u\int_{\delta_g}u'\ ,\qquad u,u'\in H^1(C,\C)\ ,
\]
with the same sign for all trivial nodes, since each is plumbed by $zz'=t_\nu$ and encircled positively; the formula is quadratic in $\delta$, so the orientation of $\delta$ does not matter. Apply it to $u=\phi(\varepsilon_i)$, $u'=\eta(\varepsilon^i)$ and sum over $i$. Since $\int_{g\delta}\phi(\varepsilon_i)=\int_\delta\phi(g^{-1}\varepsilon_i)$, and likewise for $\eta$, the contribution of $g$ is $\sum_i\int_\delta\phi(g^{-1}\varepsilon_i)\int_\delta\eta(g^{-1}\varepsilon^i)=\sum_i\int_\delta\phi(\varepsilon_i)\int_\delta\eta(\varepsilon^i)$, by the invariance of $\sum_i\varepsilon_i\otimes\varepsilon^i$. So all $|G|$ terms are equal, and since $\int_\delta\phi(\varepsilon_i)=2\pi i\,(A_0)_i$, we obtain $E_\rho(N_\nu\phi,\eta)=\pm|G|(2\pi i)^2A_0\cdot B_0$, which is \eqref{eq:PL}.

For the consequence, the formula involves $N_\nu$ only through $N_\nu|_{M_\rho}$. The monodromies around the coordinate hyperplanes commute with each other and with $G$, so each $N_\nu|_{M_\rho}$ is a flat endomorphism of the local system with fibres $M_\rho$ over the connected set of points with smooth fibre; a relation at one smooth fibre therefore holds at all of them. There $\sum_\nu k_\nu A_0^\nu\cdot B_0^\nu=c_{\mathrm{PL}}E_\rho(\sum_\nu k_\nu N_\nu\phi,\eta)=0$, and since the $A_0^\nu$, $B_0^\nu$ are holomorphic on $\Delta^5\times\mathcal U$, the sum vanishes identically.
\end{proof}

By Appendix~\ref{app:comp}, the maps that the full twists $\sigma_6^2$ and $\sigma_8^2$ of the pairs $\{6,7\}$ and $\{8,9\}$ induce on $H^1_{\mathrm{par}}$ by \eqref{eq:braidcocycle} are unipotent and have the same logarithm. At real positions with small $t_\nu>0$ these full twists are the loops around $t_{(6,7)}=0$ and $t_{(8,9)}=0$. By the proof of Proposition~\ref{prop:det}, the monodromies of $B_C$ along these loops correspond under $\tau$ to these maps times scalars, which are $1$ because both sides are unipotent. So the logarithms of the two monodromies agree on $B_C$, hence on $B_C\otimes\C\supset M_\rho$:
\begin{equation}\label{eq:dehnrelation}
N_{(6,7)}|_{M_\rho}=N_{(8,9)}|_{M_\rho}\ .
\end{equation}

\subsection{The limit of the codifferential}\label{sec:limit}
The sheaf $\pi_*\omega_{\mathcal C/\Delta}$ is locally free and commutes with base change by \ref{T:grauert}, since $h^0(\omega)$ is constant on the connected nodal fibres. Its summands $\Hom_G(\rho,\pi_*\omega_{\mathcal C/\Delta})$ and $\Hom_G(\rho^\vee,\pi_*\omega_{\mathcal C/\Delta})$ are locally free, being images of idempotents, of rank $3$ by Lemma~\ref{lem:BC} at a smooth fibre; so at $C_0$ the spaces $F^1_\rho$, $F^1_{\bar\rho}$ of Rosenlicht differentials \ref{T:rosenlicht} have dimension $3$. Fix holomorphic frames $\phi_1,\phi_2,\phi_3$ and $\eta_1,\eta_2,\eta_3$ of these summands near $C_0$. Let $\Mf$ be the $9\times12$ matrix with rows indexed by $(a,b)$, $1\le a,b\le3$, and columns by the vector fields $t_\nu\partial_{t_\nu}$ for the four trivial clusters and $\partial_x$ for the eight special points of $P_0$, with entries $\langle\KS(\cdot),\phi_a\eta_b\rangle$ at smooth fibres. By Lemma~\ref{lem:griffiths}, $\Mf$ is a column submatrix of the codifferential, so the rank of the period map at a smooth fibre is at least the rank of $\Mf$ there.

\emph{The entries.} Write $\phi_a\eta_b$ on $P_0$, and at smooth fibres on $\PP^1$, as $\pi^*(f(x)\,dx^2)$. By \ref{T:moving} the column of a branch point $x_i$ is $c_{\KS}\Res_{x_i}f\,dx$. For a node $c_\nu$, $\partial_{c_\nu}$ translates the clustered branch points, so its column is $c_{\KS}(2\pi i)^{-1}\oint f\,dx$ over a fixed circle around the collar, which is holomorphic on $\Delta^5\times\mathcal U$ and equal at $t=0$ to $c_{\KS}\Res_{x=c_\nu}f\,dx$ on $P_0$. For a trivial node, $t_\nu\partial_{t_\nu}$ is the scaling $\sum_i(x_i-c_\nu)\partial_{x_i}$ of its two branch points, and by the residue theorem on the collar its entry is $c_{\KS}\sum_i\Res_{x_i}(x-c_\nu)f\,dx=c_{\KS}\sum_nA_n\cdot B_{-n}$, the coefficient of $z^{-2}\,dz^2$ in $\phi_a\eta_b$ on the collar, $z=x-c_\nu$. All columns thus carry the same constant $c_{\KS}$, which we drop. These entries are holomorphic on all of $\Delta^5\times\mathcal U$.

\emph{The first-order term.} On the other branch $z'=t_\nu/z$, so $-A_{-n}t_\nu^{-n}$ is the coefficient of $z'^n\,dz'/z'$, an integral over a fixed circle on the side of $P_\nu$ of a section of $\pi_*\omega_{\mathcal C/\Delta}$; hence $A_{-n}$ and $B_{-n}$ are $t_\nu^n$ times holomorphic functions for $n\ge1$, compare \cite{Wo13}, and
\begin{equation}\label{eq:firstorder}
\sum_nA_n\cdot B_{-n}=A_0\cdot B_0-t_\nu\big(\phi^{\mathrm m}\cdot\eta^{\mathrm c}+\phi^{\mathrm c}\cdot\eta^{\mathrm m}\big)\big|_{t=0}+O(|t|^2)\ ,
\end{equation}
where $\phi^{\mathrm m},\eta^{\mathrm m}$ are the values at the node on the side of $P_0$ (coefficients of $dz$) and $\phi^{\mathrm c},\eta^{\mathrm c}$ those on the side of $P_\nu$ (coefficients of $dz'$). Put $\Xi_\nu=\phi^{\mathrm m}\cdot\eta^{\mathrm c}+\phi^{\mathrm c}\cdot\eta^{\mathrm m}$, a column indexed by $(a,b)$.

\emph{The relation.} By \eqref{eq:dehnrelation} and Lemma~\ref{lem:picardlefschetz}, with $\kk=(k_\nu)$ given by $k_{(6,7)}=-1$, $k_{(8,9)}=1$ and $k_\nu=0$ for the other trivial nodes, $\sum_\nu k_\nu A_0^\nu\cdot B_0^\nu\equiv0$, in any holomorphic frame. Fix $\beta_{(6,7)},\beta_{(8,9)}\in\C^\times$, choose $\beta_\nu\in\C^\times$ arbitrarily for the other trivial nodes and for $\nu=(3,4)$, and consider the curve $t_\nu=\beta_\nu s$, for all five nodes, at fixed positions, whose fibres are smooth for $s\ne0$; and the vector field $\partial_\kk=\sum_\nu k_\nu t_\nu\partial_{t_\nu}$. By \eqref{eq:firstorder}, $\Mf(s)\partial_\kk=-s\,\Xi_\kk+O(s^2)$ with $\Xi_\kk=\sum_\nu k_\nu\beta_\nu\Xi_\nu$. Replacing the column $t_{(8,9)}\partial_{t_{(8,9)}}$ by $\partial_\kk$, and this column by its quotient by $-s$, is right multiplication by an invertible matrix for $s\ne0$. As $s\to0$ the resulting matrix tends to
\[
\Mf^*=\big[\,R_\nu\ (\nu\text{ trivial},\ \nu\ne(8,9))\ \big|\ T_i\ (\text{eight points of }P_0)\ \big|\ \Xi_\kk\,\big]\ ,
\]
where $R_\nu$ is the node column $A_0^\nu\cdot B_0^\nu$ at $t=0$ and $T_i$ the column $\Res_{x_i}f\,dx$ at $t=0$. By \ref{T:semicont}, $\rk\Mf^*\le\rk\Mf(s)$ for small $s\ne0$. A change of holomorphic frames multiplies $\Mf(s)$ on the left by an invertible holomorphic matrix $L(s)$, and $\Mf^*$ by $L(0)$, so $\Mf^*$ may be computed in any basis of the Rosenlicht differentials at $C_0$.

\emph{The component of the cluster $\{3,4\}$.} The two branch points of $P_{(3,4)}$ carry the reflections $\gamma_3$, $\gamma_4$, whose fixed hyperplanes are distinct, so $\dim\Fix\langle\gamma_3,\gamma_4\rangle=2$. A $\rho$-form on the part of $C_0$ over $P_{(3,4)}$, with at most simple poles over the node, gives a class in the cohomology of the complement of the fibre over the node, and this map is injective on forms with at most logarithmic poles. By Section~\ref{sec:covers}, the $\rho$-part of that cohomology is $H^1(\PP^1\setminus\{\infty\},j_*L)$ for the local system $L$ on $P_{(3,4)}$ minus its three special points with monodromies the inverse transposes of $\gamma_3$, $\gamma_4$; for $\rho^\vee$-forms the monodromies are $\gamma_3$, $\gamma_4$. That group consists of the cocycles $(u_3,u_4)$ with $u_i\in\Img(g_i-1)$, where $g_3,g_4$ are these monodromies, modulo the coboundaries. Since $\rk(g_i-1)=1$ and the coboundaries form a space of dimension $4-\dim\Fix\langle g_3,g_4\rangle=2$, it is $0$ in both cases. So every $\rho$- and $\rho^\vee$-form at $C_0$ vanishes on this component and, by \ref{T:rosenlicht}, has residue $0$ at its node on the side of $P_0$. This is why the forms need to be written down only on $P_0$ and on the four components of the trivial nodes.

\subsection{The certificate}\label{sec:certificate}
The following computation completes the proof of Theorem~\ref{thm:dominance}.

\begin{proposition}[computer-assisted]\label{prop:certificate}
For the positions and the values $\beta_{(6,7)}$, $\beta_{(8,9)}$ of Appendix~\ref{app:comp}, the $9\times9$ minor of $\Mf^*$ formed by the columns $T_i$ at the six special points of $P_0$ other than the node of $\{1,2\}$ and $x_{13}$, $R_{(6,7)}$, $R_{(11,12)}$ and $\Xi_\kk$ equals
\begin{equation}\label{eq:certificate}
(2.6207710\ldots-2.9287922\ldots i)\cdot10^{-29}\pm6\cdot10^{-106}\ ,
\end{equation}
and in particular is non-zero.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:dominance}]
By Proposition~\ref{prop:certificate}, $\rk\Mf^*\ge9$, so $\Mf(s)$ has rank $9$ for small $s\ne0$, and the period map of $\mathcal C$ has rank $9$ at the corresponding smooth fibres. By Section~\ref{sec:plumbing} the period map of $\Hc$ has rank at least $9$ at a general point.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection{Globalization}\label{sec:globalization}
Fix a base point $C_*\in\Hc$, a $G$-stable lattice $L_\rho\subset V_\rho$, a non-zero $w\in L_\rho$, so that $E_w$ is integral on $V_\Z$ below, and let $(V,h)=(B_{C_*},h_w)$ and $\Df$ the domain of Section~\ref{sec:weiltype} for $(V,h)$. Let $V_\Z\subset V$ be the image of $\Hom_{\Z[G]}(L_\rho,H^1(C_*,\Z))$, and let $\Gamma'$ be the intersection of $U(V_\Z,h)$ with the congruence subgroup of level $N\ge3$ of the symplectic group of $(V_\Z,E_w)$, a neat arithmetic group. The covers in $\Hc$ have the automorphisms $Z(G)$, which act on $B_C$ by scalars $\chi_\rho(z)\in\mu_6\subset K$; these act trivially on $\Df$ and, since $\chi_\rho(z)^6=1$, on $\HW$. The monodromy of $B_C$ over $\Hc$, which is defined up to these scalars, preserves $V_\Z$ and $h_w$, and on a connected finite \'etale cover $\Hc'\to\Hc$ it lies in $\mu_6\Gamma'$. So the period map $\mathcal P\colon\Hc'\to\mathrm{Sh}'=\Gamma'\backslash\Df$ is well defined and holomorphic, and by Borel's extension theorem \cite{Bo72} it is algebraic. By Theorem~\ref{thm:dominance} it has rank $9=\dim\mathrm{Sh}'$ at a general point, so its image is constructible and contains a dense Zariski open subset $U'$ of $\mathrm{Sh}'$.

The map from $\mathrm{Sh}'$ to the moduli space of polarized abelian sixfolds with level-$N$ structure is algebraic, again by \cite{Bo72}, and pulling back the universal family gives an abelian scheme $\mathcal A\to\mathrm{Sh}'$ with $K$ acting by endomorphisms up to isogeny, whose fibre over the class of $J\in\Df$ has $H^1=(V_\Z,J)$. The fibre over $\mathcal P(t)$ is $K$-isogenous to $A_{C_t}$. The Weil classes of the fibres form a local system of rank $2$, which becomes trivial on a finite \'etale cover $\mathrm{Sh}''\to\mathrm{Sh}'$; let $\mathrm{Sh}''_0$ be a connected component, which maps onto $\mathrm{Sh}'$. For a flat section $\mathfrak w$ of the Weil classes over $\mathrm{Sh}''_0$, the set of points at which $\mathfrak w$ is algebraic is a countable union of closed algebraic subsets of $\mathrm{Sh}''_0$. Indeed, for Hilbert polynomials $P_1,\dots,P_l$ of subschemes of the fibres and $q\in\Q^l$, let $T$ run over resolutions of the irreducible components of the reduced fibre product over $\mathrm{Sh}''_0$ of the relative Hilbert schemes $\mathrm{Hilb}^{P_1},\dots,\mathrm{Hilb}^{P_l}$ of $\mathcal A\times_{\mathrm{Sh}'}\mathrm{Sh}''_0$, which are proper over $\mathrm{Sh}''_0$. Over the smooth $T$ the classes of the fibres of the universal families are flat sections, so the locus where $\mathfrak w=\sum_iq_i[\mathcal Z_i]$ is a union of connected components of $T$, and its image in $\mathrm{Sh}''_0$ is closed; see \cite{CS14} for this argument. By Theorem~\ref{thm:member} and Lemma~\ref{lem:isogeny} this set contains the preimage of $U'$, which has non-empty interior in the analytic topology, so by Baire's theorem one of the closed algebraic subsets has non-empty interior and is therefore all of the irreducible $\mathrm{Sh}''_0$. With $\mathfrak w$ running over a basis, the Weil classes are algebraic at every point of $\mathrm{Sh}'$.

\subsection{Every sixfold}\label{sec:everysixfold}
Let $(A,\iota,\lambda)$ satisfy (a)--(c) of Theorem~\ref{thm:main}. The forms $h_\lambda$ on $H^1(A,\Q)$ and $h$ on $V$ are $K$-Hermitian of dimension $6$, signature $(3,3)$ and determinant $\equiv-2$, by (c) and Proposition~\ref{prop:det}, so by Landherr's theorem (Section~\ref{sec:hermitian}) there is a $K$-linear isometry $f\colon H^1(A,\Q)\to V$. It maps the Riemann form $E_\lambda=\Tr_{K/\Q}(\sqrt{-3}\,h_\lambda)$ to $E=\Tr_{K/\Q}(\sqrt{-3}\,h)$, and the transported complex structure $J_A$ commutes with $K$, preserves $E$ and is positive for it, because $E_\lambda$ is the Riemann form of a polarization; so $J_A\in\Df$. The fibre of $\mathcal A$ over the class of $J_A$ has rational first cohomology $(V,J_A)\cong H^1(A,\Q)$, as Hodge structures with $K$-action. Abelian varieties up to isogeny are equivalent to polarizable rational Hodge structures of weight one (see e.g.\ \cite[Corollary~6.9]{Mi05}), so this fibre is $K$-isogenous to $A$. By Section~\ref{sec:globalization} and Lemma~\ref{lem:isogeny}, $\HW(A,\iota)$ consists of algebraic classes. This proves Theorem~\ref{thm:main}.

\appendix

\section{The computations}\label{app:comp}

This appendix describes the computations that the proof uses. The group-theoretic computations are exact: they are done in GAP~4.16.1 \cite{GAP26} with its required packages, in which elements of $K$ and of cyclotomic fields are exact numbers, and in Python with exact integers and rationals. The rank certificate of Proposition~\ref{prop:certificate} computes the eigenbases of the local monodromies, the local exponents and the binomial coefficients of the series expansions exactly; all products, the constraint matrices and their solutions, the expansions and the minors are computed in ball arithmetic \cite{Jo17}, through python-flint~0.9.0, at a precision of $320$ bits. A ball is a midpoint with a radius, and every operation returns a ball that contains the exact result. The programs are those of the repository named in the introduction.

\emph{The group and the tuple.} The group $G_{32}$ is built as the subgroup of $\mathrm{GL}_4(K)$ generated by four explicit reflections of order $3$; it has order $155520$. The thirteen matrices of Appendix~\ref{app:tuple} lie in it and generate a subgroup of order $155520$, so they generate $G_{32}$. Their product is $1$, $\gamma_1,\dots,\gamma_{12}$ are reflections of order $3$ in the two conjugacy classes of size $40$ of reflections of determinant $\zeta^2$ and $\zeta^4$, with the determinants stated in Section~\ref{sec:g32}, and $\gamma_{13}$ has order $2$, determinant $1$ and $\rk(\gamma_{13}-1)=2$, in the conjugacy class of size $90$. The commutant of the tuple consists of scalars. Also $\gamma_1\gamma_2=\gamma_6\gamma_7=\gamma_8\gamma_9=\gamma_{11}\gamma_{12}=1$, $\gamma_3\gamma_4$ has order $6$, the eight monodromies on $P_0$ of Section~\ref{sec:plumbing} commute, and $\gamma_3$, $\gamma_4$ fix a common subspace of dimension $2$.

\emph{The determinant (Proposition~\ref{prop:det}).} The parabolic cocycles of Section~\ref{sec:g32} are computed as the solutions of a linear system over $K$; they form a space of dimension $10$, the coboundaries one of dimension $4$, and a complement of the coboundaries gives a basis of $H^1_{\mathrm{par}}$, of dimension $6$. For $67$ braids of the form used in the proof of Proposition~\ref{prop:det}, each checked to fix $\gamma$, \eqref{eq:braidcocycle} gives their matrices $A_\beta$ on $H^1_{\mathrm{par}}$, all different from $1$. The equations $A_\beta^*\Omega A_\beta=\Omega$ form a linear system in the $36$ entries of $\Omega$, whose solution space has dimension $1$ over $K$. A spanning form $\Omega_0$ is made Hermitian (as $\Omega_0+\Omega_0^*$, or as $(\zeta^2-\zeta^4)\Omega_0$ if $\Omega_0^*=-\Omega_0$); its determinant, in the basis of the program, is $-128$, and exact Gaussian elimination gives the signature $(3,3)$.

\emph{The Dehn twists (equation~\eqref{eq:dehnrelation}).} For each of the five clusters $\{j,j+1\}$, the smallest power $\sigma_j^k$ that fixes $\gamma$ is computed together with its matrix $A$ on $H^1_{\mathrm{par}}$, and $N=A^o-1$ for the smallest $o\ge1$ with $(A^o-1)^2=0$. For the four trivial clusters $k=2$ and $o=1$, so $A$ is unipotent and $N=A-1$ is its logarithm, of rank $1$; these four matrices $N$ span a space of dimension $3$ over $K$, with the single relation $N_{(6,7)}=N_{(8,9)}$.

\emph{The characters (Table~\ref{tab:characters}).} The group $G$ is converted to a permutation group, and GAP computes its character table, the fourteen irreducible characters with central character $\chi_\rho$, their degrees, and their values on the classes of the $\gamma_i$. These values give $\dim M_{\rho_k}$ by \eqref{eq:CW}. The programs identify the numbering of the characters in each run of GAP with that of Table~\ref{tab:characters} through $\dim M_{\rho_k}$, requiring that exactly one such identification contains all eleven pairs of Proposition~\ref{prop:relation}, and check that it respects the degrees and the values $\chi_{\rho_k}(\gamma_1)$.

\emph{The subcovers (Proposition~\ref{prop:relation}).} The subgroups $H\supseteq Z(G)$ are taken up to conjugacy as the preimages of representatives of the conjugacy classes of subgroups of $G/Z(G)$. For each $H$, the action of the $\gamma_i$ on the cosets of $H$ gives $g(C/H)$ by the Riemann--Hurwitz formula and the local monodromies of $C\to C/H$ as elements of $H$. For each linear character $\psi$ of $H$ with $\psi|_{Z(G)}=\chi_\rho$, taken from the character table of $H$, this gives the order $m$, the exponents, $r_\psi$, and the vector $v_{H,\psi}$ by scalar products of characters. A Python program then checks in exact arithmetic that the eleven pairs of Table~\ref{tab:subcovers} occur, with the vectors of Table~\ref{tab:characters} and every entry of Table~\ref{tab:subcovers}, including $g(X_j)$ from the Riemann--Hurwitz formula and the exponents, and checks the relation \eqref{eq:relation}, the identity \eqref{eq:dimW} and the full pairing of the exponents of $\psi_j^t$ for every $t\in(\Z/m_j)^\times$.

\emph{The rank certificate (Proposition~\ref{prop:certificate}).} The eight special points of $P_0$, in the order of the clusters $\{1,2\},\{3,4\},x_5,\{6,7\},\{8,9\},x_{10},\{11,12\},x_{13}$, are placed at $x=\frac17(-13,-9,-5,-2,1,4,8,12)$. On the components of the trivial clusters $\{1,2\}$, $\{6,7\}$, $\{8,9\}$, $\{11,12\}$ the two branch points are at $y=-\frac35,\frac27$, at $y=-1,\frac47$, at $y=-\frac65,\frac57$ and at $y=-\frac75,\frac67$ respectively, with the node at $y=\infty$. The values are $\beta_{(6,7)}=\frac{2+i}3$ and $\beta_{(8,9)}=\frac{-1+2i}5$, and the program also uses $\beta_{(1,2)}=1$ and $\beta_{(11,12)}=\frac{3-i}4$, whose coefficients in $\Xi_\kk$ are balls around $0$.

On $P_0$, whose monodromies commute, a basis of $\rho$ that diagonalizes all of them, and the dual basis, are computed exactly over $K$. In such a basis the $l$-th coordinate of a form on $P_0$ of one of the two types is a multivalued differential $\prod_j(x-p_j)^{a_{jl}}\,Q_l(x)\,dx$, where $p_j$ are the special points, $a_{jl}=\tau_{jl}-1$ if the $l$-th eigenvalue of the monodromy at $p_j$ is $e^{2\pi i\tau_{jl}}$ with $0<\tau_{jl}<1$, and $a_{jl}=-1$ at a node and $0$ at a branch point if it is $1$, and $Q_l$ is a polynomial whose degree bound makes the form holomorphic at $\infty$; the forms of the other type are obtained in the same way from the inverse transposes, and similarly on the four components of the trivial nodes. Which of the two types is $\rho$ does not matter: exchanging them exchanges the two indices of the rows of $\Mf^*$. The coefficients of the $Q_l$ on $P_0$ in the basis $(x+\frac{20}7)^n$, $n\ge0$, and those of the forms on the four components, one on each, are the unknowns, $21$ of them for each type. The constraints are the opposite-residue conditions \ref{T:rosenlicht} at the four trivial nodes, four for each, and the vanishing of the residue on the side of $P_0$ at the node of $\{3,4\}$, which holds by Section~\ref{sec:limit}; the program imposes it as the four conditions given by its exact computation that $\Fix(\gamma_3\gamma_4)\cap(\Img(\gamma_3-1)+\Img(\gamma_4-1))=0$, $20$ in all. For each type, an $18\times18$ minor of the $20\times21$ constraint matrix is a ball that excludes $0$, so the solution space has dimension at most $3$; it contains the restrictions of the Rosenlicht differentials, of dimension $3$ (Section~\ref{sec:limit}), so it equals them, and a basis is obtained by solving the $18\times18$ system.

Each basis form is expanded at each special point of $P_0$ to order $3$. The columns $R_\nu$, $T_i$ and $\Xi_\nu$ are formed as the coefficient of $(x-p_j)^{-2}$ in $f$, the coefficient of $(x-p_j)^{-1}$, and the expression of Section~\ref{sec:limit} in the values of the forms at the node on both sides. The relation vector is computed in ball arithmetic: the four columns $R_\nu$ of the trivial nodes have a $3\times3$ minor that is a ball excluding $0$, so they have rank at least $3$, and by \eqref{eq:dehnrelation} and Lemma~\ref{lem:picardlefschetz} at most $3$; so they satisfy a unique relation up to scale, which is $\kk$, and a ball solve for it, normalized at $(8,9)$, gives balls of radius below $2\cdot10^{-82}$ around $0,-1,1,0$. The $9\times9$ minor of Proposition~\ref{prop:certificate} is then evaluated as a ball; its value is \eqref{eq:certificate}, the real and imaginary parts being enclosed with radii $3.7\cdot10^{-106}$ and $4.6\cdot10^{-106}$.

\section{The tuple}\label{app:tuple}

The tuple $\gamma=(\gamma_1,\dots,\gamma_{13})$ of Section~\ref{sec:g32} consists of the following matrices in $G\subset\mathrm{GL}_4(K)$, acting on column vectors; $\gamma_i$ is the local monodromy at the $i$-th of the real branch points $x_1<\dots<x_{13}$, in the convention of Section~\ref{sec:covers}.
\begin{center}
\begin{tabular}{ll}
$\gamma_{1}=\tfrac{1}{36}\begin{psmallmatrix}12-12\zeta^2&6+12\zeta^2&18&-24-12\zeta^2\\6-6\zeta^2&30-3\zeta^2&9\zeta^2&6-6\zeta^2\\18+18\zeta^2&-9\zeta^2&18-9\zeta^2&18+18\zeta^2\\-24-12\zeta^2&6+12\zeta^2&18&12-12\zeta^2\end{psmallmatrix}$ & $\gamma_{2}=\tfrac{1}{36}\begin{psmallmatrix}24+12\zeta^2&12+6\zeta^2&-18\zeta^2&-12+12\zeta^2\\-6-12\zeta^2&33+3\zeta^2&9+9\zeta^2&-6-12\zeta^2\\18&-9-9\zeta^2&27+9\zeta^2&18\\-12+12\zeta^2&12+6\zeta^2&-18\zeta^2&24+12\zeta^2\end{psmallmatrix}$ \\ \addlinespace[1.5ex]
$\gamma_{3}=\tfrac{1}{36}\begin{psmallmatrix}24+12\zeta^2&6-6\zeta^2&6+30\zeta^2&0\\6-6\zeta^2&33+3\zeta^2&-3-15\zeta^2&0\\-30-6\zeta^2&15+3\zeta^2&15+21\zeta^2&0\\0&0&0&36\end{psmallmatrix}$ & $\gamma_{4}=\tfrac{1}{36}\begin{psmallmatrix}24+12\zeta^2&24+12\zeta^2&24+12\zeta^2&0\\-12-24\zeta^2&24+12\zeta^2&-12+12\zeta^2&0\\-12-24\zeta^2&-12+12\zeta^2&24+12\zeta^2&0\\0&0&0&36\end{psmallmatrix}$ \\ \addlinespace[1.5ex]
$\gamma_{5}=\tfrac{1}{36}\begin{psmallmatrix}12-12\zeta^2&30+24\zeta^2&-6-12\zeta^2&0\\30+6\zeta^2&-6-21\zeta^2&12+15\zeta^2&0\\-6+6\zeta^2&12-3\zeta^2&30-3\zeta^2&0\\0&0&0&36\end{psmallmatrix}$ & $\gamma_{6}=\tfrac{1}{36}\begin{psmallmatrix}12-12\zeta^2&18\zeta^2&-12-6\zeta^2&-12-24\zeta^2\\-18\zeta^2&18-9\zeta^2&-9\zeta^2&18\\-12-6\zeta^2&9\zeta^2&30-3\zeta^2&-6-12\zeta^2\\-12+12\zeta^2&18+18\zeta^2&-6+6\zeta^2&12-12\zeta^2\end{psmallmatrix}$ \\ \addlinespace[1.5ex]
$\gamma_{7}=\tfrac{1}{36}\begin{psmallmatrix}24+12\zeta^2&18+18\zeta^2&-6+6\zeta^2&-24-12\zeta^2\\-18-18\zeta^2&27+9\zeta^2&-9-9\zeta^2&-18\zeta^2\\-6+6\zeta^2&9+9\zeta^2&33+3\zeta^2&-12-6\zeta^2\\12+24\zeta^2&18&6+12\zeta^2&24+12\zeta^2\end{psmallmatrix}$ & $\gamma_{8}=\tfrac{1}{36}\begin{psmallmatrix}24+12\zeta^2&-12+12\zeta^2&-12+12\zeta^2&0\\-12+12\zeta^2&24+12\zeta^2&-12+12\zeta^2&0\\-12+12\zeta^2&-12+12\zeta^2&24+12\zeta^2&0\\0&0&0&36\end{psmallmatrix}$ \\ \addlinespace[1.5ex]
$\gamma_{9}=\tfrac{1}{36}\begin{psmallmatrix}12-12\zeta^2&-24-12\zeta^2&-24-12\zeta^2&0\\-24-12\zeta^2&12-12\zeta^2&-24-12\zeta^2&0\\-24-12\zeta^2&-24-12\zeta^2&12-12\zeta^2&0\\0&0&0&36\end{psmallmatrix}$ & $\gamma_{10}=\tfrac{1}{36}\begin{psmallmatrix}12-12\zeta^2&30+24\zeta^2&-6-12\zeta^2&0\\30+6\zeta^2&-6-21\zeta^2&12+15\zeta^2&0\\-6+6\zeta^2&12-3\zeta^2&30-3\zeta^2&0\\0&0&0&36\end{psmallmatrix}$ \\ \addlinespace[1.5ex]
$\gamma_{11}=\tfrac{1}{36}\begin{psmallmatrix}36&0&0&0\\0&12-12\zeta^2&24+12\zeta^2&-24-12\zeta^2\\0&24+12\zeta^2&12-12\zeta^2&24+12\zeta^2\\0&-24-12\zeta^2&24+12\zeta^2&12-12\zeta^2\end{psmallmatrix}$ & $\gamma_{12}=\tfrac{1}{36}\begin{psmallmatrix}36&0&0&0\\0&24+12\zeta^2&12-12\zeta^2&-12+12\zeta^2\\0&12-12\zeta^2&24+12\zeta^2&12-12\zeta^2\\0&-12+12\zeta^2&12-12\zeta^2&24+12\zeta^2\end{psmallmatrix}$ \\ \addlinespace[1.5ex]
$\gamma_{13}=\tfrac{1}{36}\begin{psmallmatrix}0&36+18\zeta^2&18\zeta^2&0\\18-18\zeta^2&-9&9+18\zeta^2&0\\-18-18\zeta^2&-9-18\zeta^2&-27&0\\0&0&0&36\end{psmallmatrix}$ & \\
\end{tabular}
\end{center}
\medskip
The product $\gamma_1\gamma_2\cdots\gamma_{13}$, taken from left to right, is $1$; the other properties of the tuple used in the text are listed in Appendix~\ref{app:comp}.


\begin{thebibliography}{99}\raggedright

\bibitem{BO20}O.~Benoist and J.~C.~Ottem, Failure of the integral Hodge conjecture for threefolds of Kodaira dimension zero, Comment.\ Math.\ Helv.\ 95 (2020), 27--35, \url{https://doi.org/10.4171/CMH/479}; arXiv:\href{https://arxiv.org/abs/1802.01845}{1802.01845}.

\bibitem{We79}A.~Weil, Abelian varieties and the Hodge ring [1977c], in: {\OE}uvres Scientifiques / Collected Papers, Vol.~III, Springer, New York, 1979, \url{https://www.semanticscholar.org/paper/Abelian-varieties-and-the-Hodge-ring-Weil/70c928f5164aa467d088a6aa3b4a1a5edbacd162}.

\bibitem{La36}W.~Landherr, \"Aquivalenz Hermitescher Formen \"uber einem beliebigen algebraischen Zahlk\"orper, Abh.\ Math.\ Sem.\ Univ.\ Hamburg 11 (1936), 245--248, \url{https://doi.org/10.1007/BF02940728}.

\bibitem{Sc98}C.~Schoen, Addendum to: Hodge classes on self-products of a variety with an automorphism, Compositio Math.\ 114 (1998), 329--336, \url{https://doi.org/10.1023/A:1000566205021}.

\bibitem{Ma25}E.~Markman, Cycles on abelian $2n$-folds of Weil type from secant sheaves on abelian $n$-folds, preprint (2025), arXiv:\href{https://arxiv.org/abs/2502.03415}{2502.03415}.

\bibitem{Ma26}E.~Markman, Secant sheaves and Weil classes on abelian varieties, in: Proceedings of the International Congress of Mathematicians 2026, Vol.~3, SIAM (2026), 586--602, \url{https://doi.org/10.1137/25M1803796}; arXiv:\href{https://arxiv.org/abs/2509.23403}{2509.23403}.

\bibitem{Mos26}A.~Mostaed, McMullen's curve, the Weil locus, and the Hodge conjecture for abelian sixfolds, preprint (2026), arXiv:\href{https://arxiv.org/abs/2603.20268}{2603.20268}.

\bibitem{Sev26a}B.~Severn, Algebraicity of Weil classes on abelian sixfolds of Weil type for $\mathbb{Q}(\sqrt{-3})$ with discriminant~$-2$, preprint (2026), first posted 14 October 2026, Hexagon 2610.00246, \url{https://hexagonmath.org/abs/2610.00246}; also on Zenodo, \url{https://doi.org/10.5281/zenodo.23377273}.

\bibitem{Sev26b}B.~Severn, Weil classes on abelian sixfolds and eightfolds of Weil type for $\mathbb{Q}(\sqrt{-3})$, preprint (2026), Hexagon 2610.00387, \url{https://hexagonmath.org/abs/2610.00387}; also on Zenodo, \url{https://doi.org/10.5281/zenodo.23406637}.

\bibitem{Bo24}J.~Bouali, Degeneration of families of projective hypersurfaces and Hodge conjecture, preprint (2024), arXiv:\href{https://arxiv.org/abs/2401.03465}{2401.03465}.

\bibitem{OA26a}OpenAI, Abelian covers, Gale correspondences, and the Hodge conjecture for powers, preprint dated 6 October 2026, file \href{https://github.com/openai/math/blob/301488868beec11bfd897168433b0a64f5258559/preprints/Abelian-covers-Gale-correspondences-and-the-Hodge-conjecture-for-powers-October-6-2026/paper.pdf}{\texttt{paper.pdf}} in the GitHub repository \texttt{openai/math}.

\bibitem{OA26b}OpenAI, The rational Hodge conjecture for CM abelian varieties, preprint dated 6 October 2026, file \href{https://github.com/openai/math/blob/301488868beec11bfd897168433b0a64f5258559/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}{\texttt{paper.pdf}} in the GitHub repository \texttt{openai/math}.

\bibitem{OA26c}OpenAI, Weil classes and Hodge classes on abelian powers, preprint dated 6 October 2026, file \href{https://github.com/openai/math/blob/301488868beec11bfd897168433b0a64f5258559/preprints/Weil-classes-and-Hodge-classes-on-abelian-powers-October-6-2026/paper.pdf}{\texttt{paper.pdf}} in the GitHub repository \texttt{openai/math}.

\bibitem{Sc88}C.~Schoen, Hodge classes on self-products of a variety with an automorphism, Compositio Math.\ 65 (1988), 3--32, \url{https://www.numdam.org/item/CM_1988__65_1_3_0/}.

\bibitem{Sh79}T.~Shioda, The Hodge conjecture for Fermat varieties, Math.\ Ann.\ 245 (1979), 175--184, \url{https://doi.org/10.1007/BF01428804}.

\bibitem{Li68}D.~I.~Lieberman, Numerical and homological equivalence of algebraic cycles on Hodge manifolds, Amer.\ J.\ Math.\ 90 (1968), 366--374, \url{https://doi.org/10.2307/2373533}.

\bibitem{Kl68}S.~L.~Kleiman, Algebraic cycles and the Weil conjectures, in: Dix expos\'es sur la cohomologie des sch\'emas, Adv.\ Stud.\ Pure Math.\ 3, North-Holland, Amsterdam, 1968, 359--386.

\bibitem{GAP26}The GAP~Group, GAP -- Groups, Algorithms, and Programming, Version~4.16.1, 2026, \url{https://www.gap-system.org}.

\bibitem{Jo17}F.~Johansson, Arb: efficient arbitrary-precision midpoint-radius interval arithmetic, IEEE Trans.\ Comput.\ 66 (2017), 1281--1292, \url{https://doi.org/10.1109/TC.2017.2690633}; arXiv:\href{https://arxiv.org/abs/1611.02831}{1611.02831}.

\bibitem{ST54}G.~C.~Shephard and J.~A.~Todd, Finite unitary reflection groups, Canad.\ J.\ Math.\ 6 (1954), 274--304, \url{https://doi.org/10.4153/CJM-1954-028-3}.

\bibitem{Sc89}C.~Schoen, Cyclic covers of $\mathbb{P}^v$ branched along $v+2$ hyperplanes and the generalized Hodge conjecture for certain abelian varieties, in: Arithmetic of Complex Manifolds (Erlangen, 1988), Lecture Notes in Math.\ 1399, Springer, Berlin, 1989, 137--154, \url{https://doi.org/10.1007/BFb0095974}.

\bibitem{KR89}E.~Kani and M.~Rosen, Idempotent relations and factors of Jacobians, Math.\ Ann.\ 284 (1989), 307--327, \url{https://doi.org/10.1007/BF01442878}.

\bibitem{vGV03}B.~van Geemen and A.~Verra, Quaternionic Pryms and Hodge classes, Topology 42 (2003), 35--53, \url{https://doi.org/10.1016/S0040-9383(02)00004-6}; arXiv:\href{https://arxiv.org/abs/math/0103111}{math/0103111}.

\bibitem{De82}P.~Deligne, Hodge cycles on abelian varieties (notes by J.~S.~Milne), in: P.~Deligne, J.~S.~Milne, A.~Ogus and K.-y.~Shih, Hodge Cycles, Motives, and Shimura Varieties, Lecture Notes in Math.\ 900, Springer, Berlin, 1982, 9--100, \url{https://doi.org/10.1007/978-3-540-38955-2_3}.

\bibitem{CFG15}E.~Colombo, P.~Frediani and A.~Ghigi, On totally geodesic submanifolds in the Jacobian locus, Internat.\ J.\ Math.\ 26 (2015), no.~1, 1550005, \url{https://doi.org/10.1142/S0129167X15500056}; arXiv:\href{https://arxiv.org/abs/1309.1022}{1309.1022}.

\bibitem{Gr60}H.~Grauert, Ein Theorem der analytischen Garbentheorie und die Modulr\"aume komplexer Strukturen, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ 5 (1960), 5--64, \url{https://doi.org/10.1007/BF02684746}.

\bibitem{Te15}A.~Teleman, On the torsion of the first direct image of a locally free sheaf, Ann.\ Inst.\ Fourier (Grenoble) 65 (2015), no.~1, 101--136, \url{https://doi.org/10.5802/aif.2926}; arXiv:\href{https://arxiv.org/abs/1309.0342}{1309.0342}.

\bibitem{Wo13}S.~A.~Wolpert, Infinitesimal deformations of nodal stable curves, Adv.\ Math.\ 244 (2013), 413--440, \url{https://doi.org/10.1016/j.aim.2013.05.008}; arXiv:\href{https://arxiv.org/abs/1204.3680}{1204.3680}.

\bibitem{Sm99}I.~Smith, Lefschetz fibrations and the Hodge bundle, Geom.\ Topol.\ 3 (1999), 211--233, \url{https://doi.org/10.2140/gt.1999.3.211}; arXiv:\href{https://arxiv.org/abs/math/9907200}{math/9907200}.

\bibitem{BS25}I.~Banerjee and N.~Salter, Monodromy and vanishing cycles for sufficiently ample linear systems on simply connected surfaces, preprint (2025), arXiv:\href{https://arxiv.org/abs/2512.04018}{2512.04018}.

\bibitem{LM12}A.~Lubotzky and C.~Meiri, Sieve methods in group theory II: the mapping class group, Geom.\ Dedicata 159 (2012), 327--336, \url{https://doi.org/10.1007/s10711-011-9662-4}; arXiv:\href{https://arxiv.org/abs/1104.2450}{1104.2450}.

\bibitem{DW06}M.~Dettweiler and S.~Wewers, Variation of local systems and parabolic cohomology, Israel J.\ Math.\ 156 (2006), 157--185, \url{https://doi.org/10.1007/BF02773830}; arXiv:\href{https://arxiv.org/abs/math/0310139}{math/0310139}.

\bibitem{CW34}C.~Chevalley and A.~Weil, \"Uber das Verhalten der Integrale 1.~Gattung bei Automorphismen des Funktionenk\"orpers, Abh.\ Math.\ Sem.\ Univ.\ Hamburg 10 (1934), 358--361, \url{https://doi.org/10.1007/BF02940687}.

\bibitem{FGP15}P.~Frediani, A.~Ghigi and M.~Penegini, Shimura varieties in the Torelli locus via Galois coverings, Int.\ Math.\ Res.\ Not.\ IMRN 2015, no.~20, 10595--10623, \url{https://doi.org/10.1093/imrn/rnu272}; arXiv:\href{https://arxiv.org/abs/1402.0973}{1402.0973}.

\bibitem{Fu98}W.~Fulton, Intersection Theory, 2nd ed., Ergeb.\ Math.\ Grenzgeb.\ (3) 2, Springer, New York, 1998, \url{https://doi.org/10.1007/978-1-4612-1700-8}.

\bibitem{HWXZ21}J.~Hornbostel, M.~Wendt, H.~Xie and M.~Zibrowius, The real cycle class map, Ann.\ K-Theory 6 (2021), 239--317, \url{https://doi.org/10.2140/akt.2021.6.239}; arXiv:\href{https://arxiv.org/abs/1911.04150}{1911.04150}.

\bibitem{PZ27}D.~Patel and Y.~Zhang, Algebraicity of Hodge classes on some generalized Prym varieties, J.\ Algebra 712 (2027), 101--122, \url{https://doi.org/10.1016/j.jalgebra.2026.07.007}; arXiv:\href{https://arxiv.org/abs/2506.13729}{2506.13729}.

\bibitem{BN25}R.~Boltje and G.~Navarro, Feit's conjecture, the canonical Brauer induction formula, and Adams operations, preprint (2025), arXiv:\href{https://arxiv.org/abs/2510.03179}{2510.03179}.

\bibitem{HM82}J.~Harris and D.~Mumford, On the Kodaira dimension of the moduli space of curves, Invent.\ Math.\ 67 (1982), 23--86, \url{https://doi.org/10.1007/BF01393371}.

\bibitem{Bo72}A.~Borel, Some metric properties of arithmetic quotients of symmetric spaces and an extension theorem, J.\ Differential Geom.\ 6 (1972), 543--560, \url{https://doi.org/10.4310/jdg/1214430642}.

\bibitem{CS14}F.~Charles and C.~Schnell, Notes on absolute Hodge classes, in: Hodge Theory (E.~Cattani, F.~El~Zein, P.~A.~Griffiths and L\^e~D.~T., eds.), Math.\ Notes 49, Princeton Univ.\ Press, Princeton, NJ, 2014, 469--530, \url{https://doi.org/10.1515/9781400851478.469}; arXiv:\href{https://arxiv.org/abs/1101.3647}{1101.3647}.

\bibitem{Mi05}J.~S.~Milne, Introduction to Shimura varieties, in: Harmonic Analysis, the Trace Formula, and Shimura Varieties, Clay Math.\ Proc.\ 4, Amer.\ Math.\ Soc., Providence, RI, 2005, 265--378.

\end{thebibliography}
\end{document}